\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[a4paper,textwidth=158mm,textheight=241mm,centering,headheight=14pt]{geometry}
\usepackage{amssymb,mathtools,booktabs,array,tabularx}
\usepackage[mathscr]{euscript}
\usepackage{microtype,xcolor}
\definecolor{ink}{RGB}{23,52,92}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\tikzset{proof diagram/.style={font=\small,align=center},
 inputbox/.style={draw=ink!60,line width=.45pt,fill=ink!2,text width=40mm,
   minimum height=11.5mm,inner sep=2pt},
 resultbox/.style={inputbox,draw=ink,line width=.65pt,fill=ink!7},
 arr/.style={-{Stealth[length=1.9mm,width=1.4mm]},ink,line width=.48pt}}
\usepackage[unicode,colorlinks,allcolors=ink,hypertexnames=false,pdflang=en]{hyperref}
\hypersetup{bookmarksnumbered=true,bookmarksopen=true,bookmarksopenlevel=1,
 pdfauthor={Ziwei Hong and Mo Li},
 pdftitle={A fourth moment for angular sums and Gaussian primes in narrow sectors},
 pdfkeywords={Gaussian primes, angular sums, narrow sectors, Hecke characters, prime values of quadratic forms}}
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}

\theoremstyle{remark}

\numberwithin{equation}{section}
\allowdisplaybreaks[2]
\makeatletter
\renewcommand{\subsection}{\@startsection{subsection}{2}%
  \z@{.7\linespacing\@plus.25\linespacing}{.28\linespacing}%
  {\normalfont\bfseries\raggedright}}
\makeatother

\newcommand{\N}{\mathrm N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}

\newcommand{\Q}{\mathbb Q}
\newcommand{\OO}{\mathcal O}
\newcommand{\OOm}{\mu_{\OO}}
\newcommand{\LLm}{\Lambda_{\OO}}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\ii}{\mathrm i}
\newcommand{\1}{\mathbf 1}
\newcommand{\Sf}{\mathfrak S}

\newcommand{\aaI}{\mathfrak a}
\newcommand{\bbI}{\mathfrak b}

\newcommand{\ppI}{\mathfrak p}
\newcommand{\ddI}{\mathfrak d}
\newcommand{\fff}{\mathfrak f}

\newcommand{\SL}{\mathrm{SL}}

\newcommand{\Rea}{\operatorname{Re}}
\newcommand{\Ima}{\operatorname{Im}}
\newcommand{\eps}{\varepsilon}

\newcommand{\ad}{\mathrm{adm}}

\newcommand{\isec}[1]{Section~\ref{#1}}
\newcommand{\Corref}[1]{Corollary~\ref{#1}}
\newcommand{\Tref}[1]{Theorem~\ref{#1}}
\newcommand{\Lref}[1]{Lemma~\ref{#1}}
\newcommand{\Pref}[1]{Proposition~\ref{#1}}

\title[Angular sums and Gaussian primes in narrow sectors]
{A fourth moment for angular sums and\\ Gaussian primes in narrow sectors}
\author[Ziwei Hong]{Ziwei Hong\textsuperscript{1}}
\address{\llap{\textsuperscript{1}\enspace}School of Mathematics,
Renmin University of China, Beijing, China\newline
\hspace*{\parindent}School of Mathematics and Statistics,
University of New South Wales, Sydney, Australia}
\email{\href{mailto:ziwei.hong@unsw.edu.au}{ziwei.hong@unsw.edu.au}}
\author[Mo Li]{Mo Li\textsuperscript{2}}
\address{\llap{\textsuperscript{2}\enspace}The Chinese University
of Hong Kong, Shenzhen, China}
\email{\href{mailto:limof1995@gmail.com}{limof1995@gmail.com}}
\date{}

\begin{document}

\begin{abstract}
Let $B_P(k)$ be the sum of $\exp(\ii k\arg z)$ over the Gaussian
integers of norm of order $P$, with a smooth radial weight and
normalization $P^{-1}$. We prove that its fourth moment over
$K\le |k|\le 2K$ is $O_\eps(K^{\frac{3}{2}+\eps}P^{-2})$.
As an application we obtain an asymptotic formula for the number
of Gaussian primes of norm in $(X,2X]$ in any sector of angle
at least $X^{-\frac{10}{27}+\eps}$. We also count the prime values
of $n^2+m^2$ for $n$ in a common subinterval of $[N,2N]$ and
$1\le m\le H$, where $N^{\frac{7}{27}+\eps}\le H\le N$.
Both estimates save an arbitrary power of the logarithm.
\end{abstract}
\maketitle

\section{Introduction}

To count Gaussian primes in a sector of angle $\Delta$ we estimate
sums over primes twisted by angular characters of frequency up to
about $\Delta^{-1}$. The main difficulty occurs when the prime sum
decomposes into three factors which are simultaneously large on a
set of frequencies. We compare upper and lower bounds for the
additive energy of this set. In the lower bound, Cauchy--Schwarz
removes the arithmetic coefficients and leaves the fourth moment
of a smooth sum over the whole lattice.

\subsection{The fourth moment}
Write $\OO=\Z[\ii]$, $\N z=z\bar z$ and $e(t)=\exp(2\pi\ii t)$.
For $W\in C_c^\infty((0,\infty))$ and $k\in\Z$ put
\[
 B_P(k)=\frac{1}{P}\sum_{z\in\OO\setminus\{0\}}
          W\left(\frac{\N z}{P}\right)\exp(\ii k\arg z).
\]
By the action of the units, $B_P(k)=0$ unless $4\mid k$.

\begin{thm}\label{thm:radial}
For $K,P\ge1$ and every $\eps>0$ we have
\begin{equation}\label{eq:smoothB}
 \sum_{K\le |k|\le 2K}|B_P(k)|^4
 \ll_{\eps,W}\frac{K^{\frac{3}{2}+\eps}}{P^2}.
\end{equation}
For weights supported in a fixed compact subinterval of $(0,\infty)$
the implied constant depends on only finitely many derivative
bounds for $W$, of orders depending on $\eps$.
\end{thm}

Pouly \cite[Theorem~6.1]{P3} treats a more general sum, with a
finite character and a twist by an imaginary power of the norm.
To compare the bounds, take modulus one, set the imaginary power
equal to zero and restrict to $K\le |k|\le 2K$. For the admissible
$k$ his sum $U_P^\circ$ is then $\frac{1}{4}B_P(k)$. His estimate gives
$K^{1+o(1)}P^{-\frac{4}{3}}$ for $1\le P\le K$. For each fixed
$\delta>0$, \eqref{eq:smoothB} improves this bound by a power of
$K$ when $K^{\frac{3}{4}+\delta}\le P\le K$. At $P=K$ the exponent
of $K$ decreases from $-\frac{1}{3}+o(1)$ to $-\frac{1}{2}+o(1)$,
a saving of $K^{\frac{1}{6}+o(1)}$ in this special case.

\subsection{Primes in sectors}
We count associates separately and measure angles in radians.
We state the result for Gaussian integers of rational prime norm.
Including the primes on the axes changes the count by $O(\sqrt X)$.

\begin{thm}\label{thm:sector}
Fix $A,\eps>0$. Uniformly for arcs $\mathcal J$ of length
$\Delta\ge X^{-\frac{10}{27}+\eps}$ we have
\[
 \begin{aligned}
 &\#\{z\in\OO:X<\N z\le2X,\ \arg z\in\mathcal J,\ \N z\text{ prime}\}\\
 &\hspace{2em}=\frac{2\Delta}{\pi}\int_X^{2X}\frac{\dd t}{\log t}
       +O_{A,\eps}\big(\Delta X(\log X)^{-A}\big).
 \end{aligned}
\]
\end{thm}

Pouly \cite[Theorem~1.3]{P3} allows the length of the norm interval
to vary as well. For the interval $(X,2X]$ his theorem gives an
asymptotic formula at angular width $X^{-\frac{1}{3}-o(1)}$ and
an arbitrary logarithmic saving for $\Delta\ge X^{-\frac{1}{3}+\eps}$.
In \Tref{thm:sector} we keep the norm interval fixed and decrease
the angle by a further power of $X$.

\subsection{Primes in rectangles}
Put $X=N^2$, $L=\log N$ and $\ell=\log X$. For an interval
$I\subset[N,2N]$ write
\[
 \pi_m(I)=\#\{n\in I\cap\Z:n^2+m^2\text{ is prime}\}.
\]
We denote the Liouville and M\"obius functions by $\lambda$ and
$\mu$, respectively. Sums over $m\le H$ start at one.

\begin{thm}\label{thm:rect}
Let $A,\eps>0$ be fixed. Uniformly for $N^{\frac{7}{27}+\eps}\le H\le N$
we have
\begin{align*}
 \sup_{I\subset[N,2N]}\left|\sum_{m\le H}\pi_m(I)
   -\frac{4}{\pi}\int_0^H\!\int_I\frac{\dd x\dd y}{\log(x^2+y^2)}
                    \right|&\ll_{A,\eps}NH L^{-A},\\
 \sup_{I\subset[N,2N]}\left|\sum_{m\le H}\sum_{n\in I\cap\Z}
      f(n^2+m^2)\right|&\ll_{A,\eps}NH L^{-A}
\end{align*}
for $f=\lambda$ or $\mu$.
\end{thm}

The same interval $I$ occurs on every line. In \cite{HLlines}
we take the supremum of the absolute error separately on each
line and sum over $m$. That estimate holds for $H\ge N^{\frac{997}{3000}}$.
For the sign sums over the full rectangle, Pouly
\cite[Theorem~1.4]{P3} reaches the smaller height
$H\ge N^{\frac{2}{9}+\eps}$ with bound $O_\eps(NH\frac{\log\log N}{\log N})$.
The point of \Tref{thm:rect} is that the prime count and both
sign sums admit an arbitrary logarithmic saving throughout the
same range of heights.

We also obtain a joint expansion for the number of prime factors
of the norm and its $2$-adic valuation in \Pref{prop:rectangle}.
In \Corref{cor:lowAP} we restrict $m$ to a residue class and
compare the prime count with the sum of the singular series
on the individual lines.

\subsection{The exponents in the two applications}
Let $M$ be the upper bound for the angular frequencies. Suppose
that three normalized sums of lengths $P_1,P_2,P_3$ have respective
sizes $V_1,V_2,V_3$ on a set of $R$ frequencies. Put
\[
 Q=P_1P_2P_3,\qquad T=RV_1V_2V_3 .
\]
The sum of the absolute products on this set is of order $T$. If $T$ is large,
Cauchy--Schwarz gives a sum of $B_{P_i}(u-v)$ over pairs of
frequencies. The diagonal contributes little, and
\Tref{thm:radial} gives a lower bound for the number of solutions
of $u-v=u'-v'$ in the set. Comparing this with the upper bound
of \isec{sec:ang} gives, in the range of \Pref{prop:3new},
\[
 T^{18}Q^5\ll_\eps M^{\frac{27}{2}+\eps}.
\]
This gives a power saving as soon as $Q$ exceeds
$M^{\frac{27}{10}}$ by a fixed power of $M$. For four factors
the longest has length at least $M^{\frac{27}{40}}$, precisely
the range needed in \Lref{lem:thirty}.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[proof diagram]
\node[resultbox,text width=57mm] (a) at (-3.5,0) {Smooth fourth moment\\\Tref{thm:radial}, \S\ref{sec:radial}};
\node[inputbox,text width=57mm] (b) at (3.5,0) {Energy estimates\\\eqref{eq:guth} and \eqref{eq:dyad}, \S\ref{sec:ang}};
\node[inputbox,text width=57mm] (c) at (-3.5,-1.7) {Three factors\\\Pref{prop:3new}};
\node[inputbox,text width=57mm] (d) at (3.5,-1.7) {Truncated fourth moment\\\Lref{lem:thirty}};
\node[inputbox,text width=65mm] (e) at (0,-3.4) {Products of angular sums\\\Tref{thm:pack}};
\node[inputbox,text width=65mm] (f) at (0,-5.05) {Twisted prime sums\\\Pref{prop:project}};
\node[resultbox,text width=57mm] (g) at (-3.5,-6.75) {Primes in sectors\\\Tref{thm:sector}, \S\ref{sec:sector}};
\node[resultbox,text width=57mm] (h) at (3.5,-6.75) {Primes and signs in rectangles\\\Tref{thm:rect}, \S\S\ref{sec:block}--\ref{sec:rectexp}};
\draw[arr] (a)--(c);
\draw[arr] (b)--(d);
\draw[arr] (d)--(c);
\draw[arr] ([xshift=-17mm]b.south)--([xshift=17mm]c.north);
\draw[arr] (c.south)--([xshift=-19mm]e.north);
\draw[arr] (d.south)--([xshift=19mm]e.north);
\draw[arr] (e)--(f);
\draw[arr] ([xshift=-19mm]f.south)--(g.north);
\draw[arr] ([xshift=19mm]f.south)--(h.north);
\end{tikzpicture}
\caption{The fourth moment and its two applications.}\label{fig:sectors}
\end{figure}

For $Q$ of order $X$ we may therefore take $M=X^\kappa$ with
$\kappa<\frac{10}{27}$. The angular resolution required for a
sector is $\Delta$ and that for a rectangle is $\frac{H}{N}$.
It suffices in each case that the product of $M$ and the
resolution exceed a fixed positive power of $X$. Since $X=N^2$,
the two exponents are related by
\[
 1-2\cdot\frac{10}{27}=\frac{7}{27}.
\]

\section{The fourth moment of a smooth angular sum}\label{sec:radial}
We prove \Tref{thm:radial}. In this section we write $U\lesssim V$
if $U\ll_{\eps,W}K^\eps V$ for every $\eps>0$. We use the Fourier
transform $\widehat f(t)=\int_{\R}f(x)e(-tx)\dd x$.

\subsection{Short intervals of frequencies}

Suppose first that $P\le K$, and put $J=\sqrt K$. Since
$B_P(-k)=B_P(k)$ by conjugation of the lattice points, it suffices
to consider $k>0$. Cover $[K,2K]$ by intervals $I_\nu$ of
length $J$ with centres $k_\nu\asymp K$ spaced at least $J$
apart, allowing the first and last intervals to extend past the
endpoints. We shall prove that
\begin{equation}\label{eq:shortmany}
 \sum_\nu\left(\frac{P}{J}\sum_{k\in I_\nu}|B_P(k)|^2\right)^2
 \lesssim \frac{K}{J}.
\end{equation}
Indeed, on each interval the sum of the fourth powers is bounded
by the square of the sum of the squares. Hence \eqref{eq:shortmany}
gives \eqref{eq:smoothB} on multiplying by $(J/P)^2$.
The range $K^{\frac{3}{4}}\le P\le K^{\frac{21}{25}}$ occurs in
\cite[(20.1)]{Lines}. In the absence of a finite character or a
norm twist, we can allow $P$ to approach $K$ by estimating the
contribution of small determinants separately.

Choose a nonnegative Schwartz function $\Phi$ with compactly
supported Fourier transform such that $\Phi\ge1$ on
$[-\frac{1}{2},\frac{1}{2}]$. We may take a suitable dilation of
the squared modulus of the Fourier transform of a smooth function of
compact support. Replacing the indicator of $I_\nu$ by
$\Phi((k-k_\nu)/J)$, we expand $|B_P(k)|^2$ and use
Poisson summation in $k$. For $K$ sufficiently large the resulting
majorant for the expression in parentheses in \eqref{eq:shortmany} is
\[
 \frac{1}{P}\sum_{z,w\ne0}
 \overline{W\left(\frac{\N z}{P}\right)}W\left(\frac{\N w}{P}\right)
 \widehat\Phi\left(-\frac{J\theta}{2\pi}\right)
 \exp(\ii k_\nu\theta),\qquad \theta=\arg(w/z)\in(-\pi,\pi].
\]
Only $|\theta|\ll J^{-1}$ contributes. The assertion for bounded
$K$ follows at once from $P\le K$. There are $O(P\log(2P))$
pairs with $\theta=0$. Indeed, for each dyadic $D\ll\sqrt P$ there
are $O(D^2)$ primitive directions of length in $[D,2D)$, each
with $O(\sqrt P/D)$ multiples in the support.
Interchanging $z$ and $w$ in the part with $\theta<0$, we may
therefore restrict attention to $\theta>0$. Write
\[
 D=\begin{pmatrix}\Ima w&\Rea w\\ \Ima z&\Rea z\end{pmatrix},
 \qquad D\ii=\frac{w}{z}=x+\ii y,\qquad
 b=\det D=\Ima(w\bar z)>0,
\]
where matrices of positive determinant act by fractional linear
transformations. In a dyadic interval $b\asymp B\ll P/J$ put
$D_0=P/B$ and $T=K/D_0$. Since $y=b/\N z$, we have
\[
 x\asymp1,\qquad Y=D_0y\asymp1,\qquad D_0\gg J,\qquad B\le T.
\]

Fix a sufficiently small $\eps_0>0$. If $T\le K^{\eps_0}$,
then for each $b$ there are $O(P)$ possible values of $w\bar z$,
as its real part is $O(P)$. The divisor bound in $\Z[\ii]$
gives $\lesssim1$ representations of each value. Thus this range
contributes $\lesssim B\le K^{\eps_0}$ on each $I_\nu$.
Choosing $\eps_0$ sufficiently small in terms of $\eps$ gives
the required bound in \eqref{eq:shortmany}.

Suppose now that $T>K^{\eps_0}$. We apply duality in $\nu$
with $\sum_\nu|a_\nu|^2=1$. The two arguments of the radial
weights are $(b/B)/Y$ and $|x+\ii y|^2(b/B)/Y$. Fourier inversion
in $b/B$ separates the determinant from $x,Y$, with uniform
bounds for the derivatives of the resulting amplitudes since
$J/D_0\ll1$. We are reduced to bounding
\begin{equation}\label{eq:hyperB}
 \frac{1}{P}\sum_D c_D G(D\ii),\qquad
 G(x+\ii y)=W_0(x,D_0y)
           \sum_\nu a_\nu\exp\big(\ii k_\nu\arg(x+\ii y)\big)
\end{equation}
by $\lesssim\sqrt{K/J}$. The sum runs over all integral matrices
with $\det D\asymp B$, and $c_D$ is a bounded function of $\det D$. The function $W_0$ is supported on a
fixed compact subset of the positive quadrant, and its smooth norms
of any fixed order are integrable in the Fourier parameter.

\subsection{Periodization in the upper half-plane}

Let $\Gamma=\Gamma(3)$, and write
\[
 \mathcal P G(u)=\sum_{\gamma\in\Gamma}G(\gamma u),\qquad
 \Delta_h=-y^2(\partial_x^2+\partial_y^2),\qquad
 \dd\mu_h=\frac{\dd x\dd y}{y^2}.
\]
We first show that on $\Gamma\backslash\mathbb H$, with respect to
$\dd\mu_h$,
\begin{equation}\label{eq:periodB}
 \|\mathcal P G\|_2^2+T^{-4}\|\Delta_h\mathcal P G\|_2^2
 \lesssim D_0\left(1+\frac{D_0}{J}\right).
\end{equation}
Before periodization the integral of the cross term for
$\nu,\nu'$, with the coefficients omitted, is
\[
 \ll_l D_0\left(1+\frac{|k_\nu-k_{\nu'}|}{D_0}\right)^{-l}
\]
by repeated integration by parts in $Y$. Summing over each row
gives the bound in \eqref{eq:periodB} for $G$ on $\mathbb H$.
The same argument applies to $T^{-2}\Delta_hG$, since
$k_\nu/D_0\asymp T$ and the new amplitudes have bounded derivatives
uniformly in $\nu$.

Unfolding one copy of the periodization in its squared norm, we
consider the overlap of $G(x+\ii y)$ and $G(x'+\ii y')$, where
\[
 x'+\ii y'=\gamma(x+\ii y),\qquad
 \gamma=\begin{pmatrix}a&b'\\c&d\end{pmatrix}\in\Gamma.
\]
On the overlap $|c(x+\ii y)+d|\asymp1$, whence all four entries
are $O(D_0)$. For bounded $c$, only a bounded number of such
matrices occur, by the bounds on $x,x'$ and $\det\gamma=1$.
Cauchy--Schwarz and the estimate on $\mathbb H$ suffice for these
matrices. For the remaining ones set
\[
 u=cx+d,\qquad r=\frac{c}{D_0},\qquad A=-\frac{d}{c},\qquad
 A'=\frac{a}{c}.
\]
Then
\[
 x=A+\frac{u}{c},\qquad
 x'=A'-\frac{u}{c(u^2+r^2Y^2)},\qquad
 D_0y'=\frac{Y}{u^2+r^2Y^2}.
\]
In particular $A,A'\asymp1$ when $|c|$ is large. In the
variables $u,Y$ the difference of the two phases divided by $T$
is
\[
 \frac{k_\nu Y}{KA}
 -\frac{k_{\nu'}Y}{KA'(u^2+r^2Y^2)}
 +O\left(\frac{1}{|c|}+\frac{1}{D_0^2}\right),
\]
with the same error after any fixed number of differentiations.
Since $u^2+r^2Y^2\asymp1$, the $u$-derivative of the main term
is bounded away from zero for $|u|$ bounded away from zero.
For $|u|$ sufficiently small the two terms in its $Y$-derivative
have the same sign. Taking the lower bound for $|c|$ sufficiently
large, we obtain a uniform lower bound for the length of the
gradient. The higher derivatives of the normalized phase and the
derivatives of the amplitude are bounded. The measure in these
coordinates is $D_0\dd u\dd Y/(|c|Y^2)$, so repeated
integration by parts gives $O_l(D_0T^{-l})$ for each pair of
frequencies. The numbers of matrices and frequencies are polynomial
in $K$, and $T>K^{\eps_0}$. Summing with $l$ sufficiently
large proves the required bound for $\mathcal P G$. The argument
also applies to $T^{-2}\Delta_h\mathcal P G$, since $\Delta_h$
commutes with the action of $\Gamma$. This proves \eqref{eq:periodB}.

\subsection{Separation and multiplicity of the orbits}

We next group the matrices $D$ in \eqref{eq:hyperB} into left
$\Gamma$-orbits. Distinct images of the points $D\ii$ in the
quotient are separated by hyperbolic distance $\gg B^{-1}$.
Indeed, for $V=\operatorname{adj}(E)\gamma D$ we have
\[
 2\cosh d(\gamma D\ii,E\ii)-2
 =\frac{(V_{11}-V_{22})^2+(V_{12}+V_{21})^2}{\det D\det E}.
\]
If the numerator is nonzero it is at least one. Taking $E=D$
and using that $\Gamma(3)$ acts freely on $\mathbb H$, we see
also that the balls of radius $c_1/T$ about distinct images are
embedded and pairwise disjoint for a sufficiently small absolute
constant $c_1$, since $T\ge B$.

For each image $u$, let $n(u)$ be the number of matrix orbits
giving $u$. To estimate this multiplicity, divide $w,z$ by
their Gaussian greatest common divisor. Apart from a common unit,
this reduction commutes with integral unimodular row operations.
Two coprime pairs with the same ratio differ by a common unit.
Consequently each image determines the reduced orbit up to units,
and in particular determines its determinant $b_0$.
Triangular reduction gives at most
$[\SL_2(\Z):\Gamma]\sum_{d\mid b_0}d\lesssim b_0$
orbits of determinant $b_0$. The common multiplier has norm
$\asymp B/b_0$, so there are $O(B/b_0)$ choices for it. Thus
\[
 \sum_u n(u)^2\lesssim
 \sum_{b_0\ll B} b_0\left(\frac{B}{b_0}\right)^2\lesssim B^2.
\]
On each of the disjoint balls the interior estimate and Sobolev
embedding in dimension two give
\[
 |U(u)|^2\ll T^2\int_{d(u,v)<c_1/T}
   \big(|U(v)|^2+T^{-4}|\Delta_hU(v)|^2\big)\dd\mu_h(v).
\]
To verify the scaling, move the centre to $\ii$ and dilate the
ball to a fixed disc. In these coordinates $T^{-2}\Delta_h$ is
the Euclidean Laplacian times a smooth factor bounded away from
zero, with uniformly bounded derivatives. We apply this estimate
to $U=\mathcal P G$. As $c_D$ is constant on each orbit,
Cauchy--Schwarz and \eqref{eq:periodB} give
\[
 \frac{1}{P}\left|\sum_D c_D G(D\ii)\right|
 \lesssim\frac{BT}{P}\sqrt{D_0\left(1+\frac{D_0}{J}\right)}
 \ll\frac{T}{\sqrt J}\ll\frac{K}{J^{\frac{3}{2}}}
 =\sqrt{\frac{K}{J}} .
\]
We used $D_0\gg J$ and $J=\sqrt K$. Summing over dyadic $B$
and applying duality proves \eqref{eq:shortmany}.

\subsection{The dual sum}

For $P>K$, planar Poisson summation reduces the problem to the
preceding range with $P'=K^2/P$. The zero frequency vanishes
since $k\ne0$. For nonzero dual vectors $v$ outside the annulus
$|v|\asymp\sqrt{P'}$, the gradient of the phase on the rescaled
support is $\gg K+\sqrt P|v|$. Repeated integration by parts gives
a total contribution $O_l((P+K)^{-l})$ for any fixed $l$.
In particular the estimate follows if $P'$ is sufficiently small.

For the remaining vectors put $r=|v|/\sqrt{P'}$. Rotating $v$
onto the horizontal axis and changing scale extracts
$\exp(\ii k\arg v)$ and leaves the integral
\[
 \frac{1}{r^2}\int_{\R^2} W\left(\frac{|x|^2}{r^2}\right)
         \exp(\ii k\arg x-2\pi\ii Kx_1)\dd x.
\]
After inserting a fixed cutoff in $r$, this integral and each of
its fixed-order derivatives in $r$ are $O(K^{-1})$ by
two-dimensional stationary phase. Indeed the Hessian of $\arg x$
is uniformly nondegenerate on the annulus. Fourier inversion in
$\log r$, with a slightly wider cutoff, now gives $P'/K$ times
an integral of sums of the form $B_{P'}(k)$ with the new cutoff
multiplied by $r^{\ii t}$. The Fourier coefficients are
$\ll_l(1+|t|)^{-l}$ uniformly in $k$. The preceding bound
depends on only finitely many derivatives of the weight and hence
introduces at most a fixed power of $1+|t|$. By the triangle
inequality in $\ell^4$, the fourth moment is
\[
 \lesssim\left(\frac{P'}{K}\right)^4
           K^{\frac{3}{2}}(P')^{-2}
 =K^{\frac{3}{2}}P^{-2}.
\]
When $P'\asymp1$ the bound $O(K^{-1})$ for each of the boundedly
many dual integrals suffices. This completes the proof.\hfill$\square$

\section{Large values of angular sums}\label{sec:ang}

Let $0<c_0<C_0$ and $C>0$ be fixed. For $1\le P\le M^{C_0}$ put
\[
 A_P(k)=\frac{1}{P}\sum_{z\in\Z[\ii]\setminus\{0\}}
              b_z\exp(\ii k\arg z),\qquad k\in\Z,
\]
where $|b_z|\le1$ and $b_z=0$ unless
$c_0\sqrt P\le |z|\le C_0\sqrt P$. The coefficients are independent
of $k$. In particular, we may support them on a choice of one
generator of each ideal. We take arguments modulo $2\pi$ and write
$U\lesssim V$ if $U\ll_\eps M^\eps V$ for every $\eps>0$.

We shall need a power saving in the fourth moment of $A_P$ on a
set of frequencies on which $|A_P(k)|\le M^{-\rho}$. In the
application to a product of four sums, the longest sum has length
at least $M^{\frac{27}{40}}$. For this range we give a proof
following \cite[Theorem~1]{Energy}, using moments of order at most
sixteen over primitive Gaussian integers. We first give the estimates
for a single set of large values in a form which will also be used
for products of three sums.

\subsection{The angular large sieve}
For any fixed positive integer $j$ we have
\begin{equation}\label{eq:lsangle}
 \sum_{|k|\le CM}|A_P(k)|^{2j}\lesssim 1+\frac{M}{P^j}.
\end{equation}
Indeed, on expanding $A_P(k)^j$ and collecting terms with the same
product, we obtain coefficients of size at most $P^{-j}M^{o(1)}$
by the divisor bound in $\Z[\ii]$. We next collect the products
on each ray from the origin. We call $v\in\Z[\ii]$ primitive if
its two coordinates are coprime, and denote by $\mathcal P_D$ the
set of such $v$ with $D\le|v|<2D$. For each $v\in\mathcal P_D$
there are $O(P^{\frac{j}{2}}/D)$ distinct products on the ray
through $v$. Thus the sum of squares of the absolute values of the
coefficients on the rays is
\[
 \ll P^{-2j}M^{o(1)}
    \sum_{\substack{D\ll P^{\frac{j}{2}}\\D\ \mathrm{dyadic}}}
          D^2\left(\frac{P^{\frac{j}{2}}}{D}\right)^2
 \ll P^{-j}M^{o(1)}.
\]
The distinct arguments are spaced by $\gg P^{-j}$, since the
determinant of two noncollinear Gaussian integers has absolute
value at least one. The large sieve gives \eqref{eq:lsangle}.

For coefficients bounded by a divisor function of fixed order,
the loss in \eqref{eq:lsangle} may be taken to be a fixed power
of $\log(2M)$. To see this, write $P$ for the norm length after
convolution. By increasing $h$ we may bound the unnormalized
coefficients by $\tau_h(\N z)$, since the number of ordered ideal
factorizations of fixed length is bounded by such a divisor
function. Write $z=gv$ with $g\ge1$ an integer and $v$ primitive.
Whenever $gv$ belongs to the annulus, the number of multiples of
$v$ there is $O(g)$. Cauchy--Schwarz on each ray therefore gives
\[
 \sum_{v\ \mathrm{primitive}}\left|\sum_g b_{gv}\right|^2
 \ll \sum_{g\ll\sqrt P}g\,\tau_h(g)^4
       \sum_{\N v\asymp P/g^2}\tau_h(\N v)^2
 \ll P(\log(2P))^{O_h(1)} .
\]
Here we used the usual divisor moment bounds and the fact that an
integer $n$ has $O(\tau_2(n))$ representations as a Gaussian norm.

\subsection{Moments over primitive directions}
For $D\ll M^{C_0}$, arbitrary complex coefficients $c_v$ and any
fixed integer $j\ge2$, we claim that
\begin{equation}\label{eq:primsix}
 \sum_{|k|\le CM}\left|\sum_{v\in\mathcal P_D}
           c_v\exp(\ii k\arg v)\right|^{2j}
 \lesssim (M+D^{2j})\left(\sum_{v\in\mathcal P_D}|c_v|^2\right)^j .
\end{equation}
On raising the inner sum to the $j$th power, the distinct arguments
are spaced by $\gg D^{-2j}$. By the large sieve it suffices to
estimate the sum of the squared absolute values of the coefficients
on the rays. In the expansion of this sum we conjugate the last $j$
Gaussian integers. We may then take absolute values and sum over
all $v_1,\ldots,v_{2j}\in\mathcal P_D$ for which $\prod_i v_i$ is
a nonzero rational integer. The weights are $|c_{v_i}|$ for $i\le j$
and $|c_{\overline{v_i}}|$ for $i>j$.

No inert prime divides a primitive Gaussian integer. Above each
split prime, the two conjugate prime ideals occur in the product
with the same multiplicity. Pair their occurrences bijectively.
The members of each pair must belong to different factors, since
a factor divisible by both prime ideals would fail to be primitive.
The prime ideal above $2$ occurs at most once in each factor and
with even total multiplicity, so we may pair its occurrences as
well. For $i<l$, let $\mathfrak d_{il}$ be the product of the prime
ideals at $i$ paired with those at $l$. Then
\[
 (v_i)=\prod_{l<i}\overline{\mathfrak d_{li}}
             \prod_{l>i}\mathfrak d_{il}.
\]
Sum the weight at $i$ over the at most four generators of the ideal
on the right belonging to $\mathcal P_D$. The resulting function
of the $2j-1$ ideals incident to $i$ has squared $\ell^2$ norm
$\ll M^{o(1)}\sum_v|c_v|^2$, by the divisor bound for ordered
factorizations into $2j-1$ ideals. Summing the product of the
$2j$ functions over all $\mathfrak d_{il}$ counts each admissible
tuple at least once. Each variable occurs in exactly two functions,
so Cauchy--Schwarz in one variable at a time bounds the sum by the
product of their $\ell^2$ norms. This proves \eqref{eq:primsix}.

\subsection{The additive energy of a set of large values}
Let $W\subset[-CM,CM]\cap\Z$ be a nonempty set on which
$|A_P(k)|\ge V>0$. Put
\[
 R=|W|,\quad r(h)=\#\{(u,v)\in W^2:u-v=h\},\quad
 E=\sum_h r(h)^2,\quad F(\alpha)=\sum_{u\in W}\exp(\ii u\alpha).
\]
Let $B(h)$ denote $A_P(h)$ with coefficients equal to one throughout
the annulus. Choose $|\eta_u|=1$ so that $\eta_u A_P(u)=|A_P(u)|$.
Applying Cauchy--Schwarz in $z$ to $\sum_{u\in W}\eta_u A_P(u)$
and expanding the square, we obtain
\begin{equation}\label{eq:gram}
 R^2V^2\ll R+\sum_{h\ne0}r(h)|B(h)|
 \lesssim R+E^{\frac{1}{2}}\left(1+\frac{M}{P}\right)^{\frac{1}{2}} .
\end{equation}
In the last step we used \eqref{eq:lsangle} with $j=1$.

For an upper bound on $E$, we follow \cite[Lemma~11.4]{GM}.
There are $E$ triples $(u,v,w)\in W^3$ with $u+v-w\in W$.
Extending the sum of squares over these triples to all of $W^3$
and expanding gives
\begin{equation}\label{eq:guth}
 EV^2\le\sum_{u,v,w\in W}|A_P(u+v-w)|^2
 \le\frac{1}{P^2}\sum_{z,z'}|F(\arg(z\overline{z'}))|^3,
\end{equation}
where $z,z'$ range over the annulus. Indeed, the sum over the
three frequencies gives $F^2\overline F$ at the argument of
$z\overline{z'}$. For $v\in\mathcal P_D$ there are $O(P/D)$
possible products $z\overline{z'}$ on its ray and each has at
most $M^{o(1)}$ representations. Thus the contribution from these
directions to \eqref{eq:guth} is at most $M^{o(1)}$ times
\begin{equation}\label{eq:dyad}
 \frac{1}{PD}\sum_{v\in\mathcal P_D}|F(\arg v)|^3
 \ll\min\left\{\frac{DR^3}{P},
               \frac{D^2+M}{PD}\sqrt{RE}\right\}.
\end{equation}
The first estimate uses $|F|\le R$. For the second we apply
Cauchy--Schwarz and the large sieve to $F$ and $F^2$, whose
coefficients have squared $\ell^2$ norms $R$ and $E$, respectively.

In particular, for $P\le M$ we recover the estimate
\begin{equation}\label{eq:quicknew}
 RV^4\lesssim V^2+\left(\frac{M}{P}\right)^{\frac{1}{3}}
                  V^{\frac{4}{3}}+MP^{-\frac{7}{5}}
\end{equation}
of \cite[(1.9)]{Energy}. Indeed, $D\ll P$, so the term involving
$D^2$ in \eqref{eq:dyad} is $O(\sqrt{RE})$. Taking the geometric
mean of the other term and the first bound there, and summing
over dyadic $D$, gives
\[
 EV^2\lesssim\sqrt{RE}
       +\frac{M^{\frac{1}{2}}}{P}R^{\frac{7}{4}}E^{\frac{1}{4}}.
\]
Consequently
\[
 E\lesssim RV^{-4}
   +M^{\frac{2}{3}}P^{-\frac{4}{3}}R^{\frac{7}{3}}V^{-\frac{8}{3}}.
\]
If $RV^2\ll1$ the first term in \eqref{eq:quicknew} suffices.
Otherwise \eqref{eq:gram} gives $R^4V^4\lesssim EM/P$ and the
last two terms in \eqref{eq:quicknew} follow on substitution.

For the fourth moment we need a further estimate in the ranges
where $D$ is small. By duality in \eqref{eq:primsix} we have
\[
 \sum_{v\in\mathcal P_D}|F(\arg v)|^2
 \lesssim R^{2-\frac{1}{j}}(M+D^{2j})^{\frac{1}{j}}.
\]
Multiplication by $R$ bounds the third moment in \eqref{eq:dyad}.
Choose the dyadic interval contributing most to the right hand
side of \eqref{eq:guth}. Along any sequence on which the following
exponents have limits, write
\[
 P=M^{p+o(1)},\quad V=M^{-\beta+o(1)},\quad R=M^{r+o(1)},\quad
 E=M^{e+o(1)},\quad D=M^{d+o(1)} .
\]
Put $a=1-p$ and $x_+=\max\{x,0\}$. Using $d\le p$ and the two
bounds in \eqref{eq:dyad} in reverse order, followed by the
primitive moment bound, we obtain
\begin{align}
 e&\le r+4\beta+2(a-d)_+,\label{eq:eupper}\\
 e&\le 2\beta+3r+d-p,\label{eq:etrivial}\\
 e&\le 2\beta+\left(3-\frac{1}{j}\right)r+d-p+
                      \left(\frac{1}{j}-2d\right)_+ .\label{eq:e6}
\end{align}
In particular, the same $d$ occurs in all three inequalities and
for every choice of $j$.

\subsection{A truncated fourth moment}
The restriction on $|A_P(k)|$ in the following lemma is necessary
for general coefficients, since $A_P(0)\asymp1$ when $b_z=1$
throughout the annulus.

\begin{lem}\label{lem:thirty}
Let $\rho>0$ be fixed. If $P\ge M^{\frac{27}{40}}$, then for some
$c>0$ depending only on $\rho,c_0,C_0$ and $C$ we have
\begin{equation}\label{eq:trunc}
 \sum_{\substack{|k|\le CM\\ |A_P(k)|\le M^{-\rho}}}|A_P(k)|^4
 \ll M^{-c}.
\end{equation}
\end{lem}

\begin{proof}
Suppose that \eqref{eq:trunc} fails. Along a sequence of values of $M$
tending to infinity the left hand side is at least $M^{-o(1)}$.
The terms with $|A_P(k)|<M^{-1}$ contribute $O(M^{-3})$. By dyadic
subdivision there is a set $W$ of $R$ frequencies in the sum with
\[
 V\le |A_P(k)|\le 2V\quad(k\in W),\qquad RV^4\ge M^{-o(1)}.
\]
By \eqref{eq:lsangle} with $j=2$ we have $RV^4\le M^{o(1)}$.
Passing to a subsequence, we use the notation of
\eqref{eq:eupper}--\eqref{eq:e6}, with $r=4\beta$ and $\beta\ge\rho$.
The second moment in \eqref{eq:lsangle} gives
\[
 0<2\rho\le 2\beta\le a=1-p\le\frac{13}{40}.
\]
In particular $R^2V^2=M^{6\beta+o(1)}$ dominates the diagonal term
$R$ in \eqref{eq:gram}, whence
\begin{equation}\label{eq:lowerE}
 e\ge12\beta-a.
\end{equation}
On the other hand, \eqref{eq:e6} becomes
\begin{equation}\label{eq:gj}
 e\le\left(14-\frac{4}{j}\right)\beta+d-p+
                  \left(\frac{1}{j}-2d\right)_+ .
\end{equation}

We first show that $\beta\le\frac{a}{4}$. Otherwise
\eqref{eq:lowerE} and \eqref{eq:eupper} imply
$d\le\frac{3}{2}a-2\beta<a$. Comparing \eqref{eq:lowerE} with
\eqref{eq:etrivial} and \eqref{eq:gj}, we obtain
\[
 \frac{7}{20}\le 1-2a\le
 \min\left\{d+2\beta,\,
 d+\left(2-\frac{4}{j}\right)\beta+
        \left(\frac{1}{j}-2d\right)_+\right\}.
\]
For $d\ge\frac{1}{4}$ the choice $j=2$ bounds the minimum by
$d<a\le\frac{13}{40}$. For $\frac{1}{6}\le d<\frac{1}{4}$, taking
$j=3$ gives an upper bound
$d+\frac{2}{3}\beta\le\frac{2}{3}d+\frac{a}{2}<\frac{1}{3}$.
If $\frac{1}{16}\le d<\frac{1}{6}$, take
$j=\lceil\frac{1}{2d}\rceil$, so that $4\le j\le8$. Since
$\beta\le\frac{13}{80}<\frac{1}{6}$, the minimum is at most
\[
 \frac{1}{2(j-1)}+\frac{1}{6}\left(2-\frac{4}{j}\right)
 \le\frac{1}{3}.
\]
Finally, if $d<\frac{1}{16}$ we take $j=8$ and bound the minimum
by the average of its two entries. The resulting bound is
\[
 \frac{1}{16}+\frac{7}{4}\beta\le\frac{111}{320}
       =\frac{7}{20}-\frac{1}{320}.
\]
This gives a contradiction in each case.

It follows that $e\le8\beta$. Indeed, for $d\ge a$ this is
\eqref{eq:eupper}. For $\frac{1}{4}\le d<a$ we use \eqref{eq:gj}
with $j=2$ and $d+4\beta\le2a<p$. For
$\frac{1}{6}\le d<\frac{1}{4}$ we take $j=3$ and use
$d+\frac{14}{3}\beta\le\frac{1}{4}+\frac{7}{6}a<p$.
For $d<\frac{1}{6}$, \eqref{eq:etrivial} suffices since
$d+6\beta\le\frac{1}{6}+\frac{3}{2}a<p$.

We now pass from $W$ to a set of differences of its elements.
In \eqref{eq:gram} the terms with $|B(h)|<M^{-2}$ contribute
at most $R^2M^{-2}=o(R^2V^2)$. Hence there is a dyadic level
$W'$ of $|B(h)|$ among the nonzero differences for which
\[
 \sum_{h\in W'}r(h)|B(h)|\ge M^{6\beta-o(1)}.
\]
After passing to a further subsequence write $|W'|=M^{r'+o(1)}$
and $|B(h)|=M^{-\beta'+o(1)}$ on $W'$. Since
$\sum_{h\in W'}r(h)\le\min\{R^2,\sqrt{|W'|E}\}$ and $e\le8\beta$,
we have
\[
 6\beta\le8\beta-\beta',\qquad
 6\beta\le4\beta+\frac{r'}{2}-\beta'.
\]
The fourth moment in \eqref{eq:lsangle} applied to $B$ gives
$r'\le4\beta'$. The three inequalities force
$\beta'=2\beta$ and $r'=4\beta'$.

Thus $W'$ satisfies the same conditions as $W$ with $A_P$
replaced by $B$ and $\beta$ by $2\beta$. The parameter $a$ is
unchanged. Repeating the argument gives $2^l\beta\le\frac{a}{4}$
for every fixed $l$. At each step the frequency interval at most
doubles, so the estimates remain uniform for any fixed number of
steps. Choosing $l$ with $2^l\rho>\frac{13}{160}$ gives the
required contradiction.
\end{proof}

\section{Products of angular sums}\label{sec:group}

We retain the notation of \isec{sec:ang}. The sums in a product
may have different coefficients, even when their lengths coincide.

\begin{thm}\label{thm:pack}
Let $\ell$ be a fixed positive integer and let $C,\rho,\sigma>0$
be fixed. Suppose that $1\le P_i\le M$ for $1\le i\le\ell$,
$\mathcal K\subset[-CM,CM]\cap\Z$ and
\[
 \prod_{i=1}^{\ell}P_i\ge M^{\frac{27}{10}+\sigma},\qquad
 |A_{P_i}(k)|\le M^{-\rho}\quad(1\le i\le\ell,\ k\in\mathcal K).
\]
Then for some $c>0$ depending only on the fixed parameters we have
\[
 \sum_{k\in\mathcal K}\prod_{i=1}^{\ell}|A_{P_i}(k)|\ll M^{-c}.
\]
The same conclusion holds for coefficients bounded uniformly by
$M^{o(1)}$.
\end{thm}

We shall group the factors so that the product of any two lengths
exceeds $M$. If at least four groups remain, the angular large
sieve and \Lref{lem:thirty} suffice. For three groups we estimate
the additive energy of a common set of large values. The fourth
moment in \Tref{thm:radial} enters in the lower bound for this
energy.

\subsection{Three factors}
\begin{prop}\label{prop:3new}
Suppose that the hypotheses of \Tref{thm:pack} hold with $\ell=3$
and coefficients bounded by one in absolute value. Let
$W\subset\mathcal K$ and suppose that
\[
 |A_{P_i}(k)|\ge V_i>0\qquad(k\in W,\ 1\le i\le3).
\]
Then $|W|V_1V_2V_3\ll M^{-\delta}$ for some $\delta>0$ depending
only on the fixed parameters.
\end{prop}

\begin{proof}
Put
\[
 Q=P_1P_2P_3,\qquad R=|W|,\qquad T=RV_1V_2V_3.
\]
Since $P_i\ge Q/M^2\ge M^{\frac{7}{10}+\sigma}$,
\Lref{lem:thirty} gives $RV_i^4\ll M^{-\eta}$ for some
$\eta>0$ and all three indices. Fix
$0<\delta<\min\{\frac{\eta}{2},\frac{\sigma}{4}\}$ and suppose
that $T\ge M^{-\delta}$. Multiplying the three estimates
$RV_i^2\lesssim M/P_i$ from \eqref{eq:lsangle}, we obtain
\begin{equation}\label{eq:prodsecond}
 RT^2\lesssim\frac{M^3}{Q},\qquad R\ll M^{\frac{3}{10}}.
\end{equation}
On the other hand, for $\{i,j,l\}=\{1,2,3\}$ we have
\[
 RV_i^2=\frac{T^2}{(RV_j^4)^{\frac{1}{2}}(RV_l^4)^{\frac{1}{2}}}
 \gg M^{\eta-2\delta}.
\]
Thus the diagonal term in the Gram matrix estimate is negligible
for each of the three sums.

Write $r(h)=\#\{(u,v)\in W^2:u-v=h\}$ and $E=\sum_h r(h)^2$.
Fix $i$ and abbreviate $P=P_i$, $V=V_i$. Choose $|\xi_u|=1$ so
that $\xi_u A_P(u)=|A_P(u)|$. By Cauchy--Schwarz in $z$ we have
\[
 R^2V^2\ll\frac{1}{P}\sum_{z\ne0}
 \Phi\left(\frac{\N z}{P}\right)
 \left|\sum_{u\in W}\xi_u\exp(\ii u\arg z)\right|^2,
\]
where $\Phi$ is a nonnegative smooth function of compact support
in $(0,\infty)$ majorizing the indicator of $[c_0^2,C_0^2]$.
The square allows us to insert this majorant before expanding.
Taking $B_P$ in \Tref{thm:radial} with weight $\Phi$, the terms
with $u=v$ contribute $RB_P(0)\ll R=o(R^2V^2)$. Since
\[
 \|r\|_{\frac{4}{3}}\le\|r\|_1^{\frac{1}{2}}\|r\|_2^{\frac{1}{2}}
 =RE^{\frac{1}{4}},
\]
H\"older's inequality and \Tref{thm:radial} on dyadic intervals
give
\[
 R^2V^2\ll\sum_{0<|h|\le2CM}r(h)|B_P(h)|
 \lesssim RE^{\frac{1}{4}}M^{\frac{3}{8}}P^{-\frac{1}{2}}.
\]
It follows that
\begin{equation}\label{eq:3lower}
 \frac{R^4V^8P^2}{M^{\frac{3}{2}}}\lesssim E.
\end{equation}

For the upper bound we estimate the contribution of each dyadic
range $D\ll P$ in \eqref{eq:guth}. If $D\ge M/P$, the second bound
in \eqref{eq:dyad} is $O(\sqrt{RE})$. For $D<M/P$ we show that
the contribution is $\lesssim R^{\frac{3}{2}}$. Indeed, if
$D\le M^{\frac{1}{4}}$, the first bound in \eqref{eq:dyad} gives
\[
 \frac{DR^3}{P}\ll R^{\frac{3}{2}},
 \qquad D R^{\frac{3}{2}}\ll M^{\frac{1}{4}+\frac{9}{20}}
 =M^{\frac{7}{10}}\le P.
\]
If $M^{\frac{1}{4}}<D<M/P$, put
$F(\alpha)=\sum_{u\in W}\exp(\ii u\alpha)$. By duality in
\eqref{eq:primsix} with $j=2$ and the bound $|F|\le R$, we get
\begin{align*}
 \frac{1}{PD}\sum_{v\in\mathcal P_D}|F(\arg v)|^3
 &\lesssim \frac{R^{\frac{5}{2}}}{PD}(M+D^4)^{\frac{1}{2}}\\
 &\ll R^{\frac{3}{2}}\frac{RM}{P^2}\ll R^{\frac{3}{2}}.
\end{align*}
Here we used \eqref{eq:prodsecond} and $P\ge M^{\frac{7}{10}}$.
Since $E\ge r(0)^2=R^2$, summation over $D$ gives
\[
 EV^2\lesssim\sqrt{RE},\qquad E\lesssim RV^{-4}.
\]

The same energy occurs in all three estimates. Multiplying the
lower bounds \eqref{eq:3lower} and then the upper bounds, we find
\[
 \frac{R^4T^8Q^2}{M^{\frac{9}{2}}}\lesssim E^3
 \lesssim\frac{R^7}{T^4}.
\]
Eliminating $R$ by \eqref{eq:prodsecond} gives
\begin{equation}\label{eq:newS}
 T^{18}Q^5\lesssim M^{\frac{27}{2}}.
\end{equation}
Thus $T\lesssim M^{-\frac{5\sigma}{18}}$, contradicting
$T\ge M^{-\delta}$ for sufficiently large $M$.
\end{proof}

\subsection{Grouping the factors}
\begin{proof}[Proof of \Tref{thm:pack}]
The product of two angular sums is an angular sum of length equal
to the product of their lengths. The coefficients are obtained by
convolution in $\Z[\ii]$. As $\ell$ is fixed, the divisor bound
shows that the coefficients of any such product are bounded by
$M^{o(1)}$, and the constants defining the annuli may be chosen
uniformly for all the products.

Combine the two shortest sums as long as the product of their
lengths is at most $M$. At least three sums remain, since the
product of all the lengths exceeds $M^2$. Each remaining sum is
bounded in absolute value by $M^{-\rho}$ on $\mathcal K$. Divide
each by the larger of one and the maximum modulus of its coefficients.
This preserves the pointwise bound and costs at most $M^{o(1)}$
in the final estimate. Denote the resulting sums by $A_{Q_j}$
with $Q_1\le\cdots\le Q_s$. We have $Q_1Q_2>M$.

If $s\ge5$, apply Cauchy--Schwarz to $A_{Q_1}A_{Q_2}$ and
$A_{Q_3}A_{Q_4}$. By \eqref{eq:lsangle} with $j=1$, each product
has second moment $\lesssim1$, since its length exceeds $M$.
The remaining factors contribute at most $M^{-\rho}$ pointwise.

If $s=4$, then $Q_3>M^{\frac{1}{2}}$ and
$Q_4\ge M^{\frac{27}{40}+\frac{\sigma}{4}}$. H\"older's inequality
gives
\[
 \sum_{k\in\mathcal K}\prod_{j=1}^4|A_{Q_j}(k)|
 \le\left(\sum_{k\in\mathcal K}|A_{Q_1}(k)A_{Q_2}(k)|^2\right)^{\frac{1}{2}}
 \prod_{j=3}^4\left(\sum_{k\in\mathcal K}|A_{Q_j}(k)|^4\right)^{\frac{1}{4}}.
\]
The first two moments on the right are $\lesssim1$ by
\eqref{eq:lsangle}, and the last is $\ll M^{-c}$ for some $c>0$
by \Lref{lem:thirty}.

Finally, if $s=3$, the frequencies at which any one of the sums
has modulus less than $M^{-2}$ contribute $O(M^{-1})$. We divide
the remaining frequencies into $O((\log M)^3)$ sets according to
the dyadic ranges of the three moduli. By \Pref{prop:3new} each
set contributes $O(M^{-\delta})$, which completes the proof.
\end{proof}

Some restriction on the range of $k$ is necessary. For instance,
let $M$ be a square and take three sums of length $M$, each with
the single nonzero coefficient $b_{\sqrt M}=1$ in an annulus
containing $\sqrt M$. Then $A_M(k)=M^{-1}$ for every $k$. The
length and pointwise conditions hold with $\sigma=\frac{1}{10}$
and $\rho=\frac{1}{2}$, whereas $\sum_{1\le k\le M^3}|A_M(k)|^3=1$.

\section{Twisted sums over Gaussian ideals}\label{sec:proj}

In applying \Tref{thm:pack} to primes we must allow both an angular
character and a character of finite modulus. The latter arises when
we prescribe a residue class for the ordinate. We shall obtain a
bound for the sum of the absolute values of the nonzero Fourier
coefficients, uniform in this character.

Let $\OO=\Z[\ii]$, $X=N^2$, $L=\log N$ and $\ell=\log X$. We use
$\OOm$ and $\LLm$ for the M\"obius and von Mangoldt functions on the
nonzero integral ideals of $\OO$. Let $\chi$ be a character modulo
$(q)$, extended by zero on the nonunits, where $1\le q\le L^C$.
For $k\in\Z$ the formula
\[
 \psi_k((z))=\chi(z)\exp(\ii k\arg z)
\]
defines a character on ideals prime to $(q)$ precisely when
$\chi(\ii)\ii^k=1$. We call such $k$ admissible and indicate the
restriction by a superscript $\ad$. Write
\[
 A(P,k,t;G)=\frac{1}{P}\sum_{\aaI}G(\aaI)\psi_k(\aaI)
       \left(\frac{\N\aaI}{P}\right)^{-\ii t}
       W\left(\frac{\N\aaI}{P}\right),
\]
where $W$ is smooth, supported in a fixed compact subinterval of
$(0,\infty)$ and satisfies $\|W^{(j)}\|_\infty\ll_j L^{O_j(1)}$ for
every fixed $j\ge0$. Thus $P$ measures length in the norm. Throughout
this section $C,\gamma>0$ are fixed, $X^\gamma\le P\le X^C$ and
$|k|+|t|\le X^C$, unless specified otherwise.

\subsection{Individual estimates}
For $k\ne0$ put $T_1=2+|k|+|t|$. We shall use the estimates
\begin{equation}\label{eq:pairproj}
 |A(P,k,t;1)|\ll L^{C_j}
        \left(\frac{T_1^2}{P^{j+2}}\right)^{\frac{1}{2^{j+2}-2}}
        \qquad (j=0,1,2,\ldots).
\end{equation}
The first two bounds are $T_1/P$ and $T_1^{\frac{1}{3}}/\sqrt P$,
up to powers of $L$. They will suffice when we have two other sums
to which we can apply the large sieve. For shorter factors we shall
choose $j$ in terms of a lower bound for $\log P/\log X$. Replacing
$W(u)$ by $W(u)\log(Pu)$ gives the same estimates with $G=\log\N$,
on increasing $C_j$.

For $G=\OOm$ or $\LLm$ and every fixed $D>0$, we have
\begin{equation}\label{eq:pntproj}
 A(P,k,t;G)=\1_{\{G=\LLm,\ k=0,\ \chi\ {\rm principal}\}}
     \int_0^\infty W(u)u^{-\ii t}\dd u+O_D(L^{-D}).
\end{equation}
This holds also for $P\ge\exp((\log X)^{\frac{19}{20}})$ in place of
$P\ge X^\gamma$. For $G=\OOm$ an additional restriction of $\N\aaI$
to an interval is permissible. We prove \eqref{eq:pntproj} first.

\subsection{The Hecke \texorpdfstring{$L$}{L}-functions}
Let $\fff$ be the finite conductor of the primitive character inducing
$\psi_k$, so that $\N\fff\le q^2\le L^{2C}$. We use the reduction
in \cite[Lemma~6.1]{P} to obtain a zero-free region
\[
 \Rea s\ge1-cL^{-\frac{3}{4}},\qquad |k|+|\Ima s|\le X^{C'}
\]
for $L(s,\psi_k)$, with the principal pole removed. Here $C'>0$ is
arbitrary and $c=c(C,C')>0$.

Let $e_0$ be the number of units congruent to $1$ modulo $\fff$.
Then $e_0\in\{1,2,4\}$ and $e_0\mid k$. The character
$u\mapsto u^{-e_0}$ on the image of the units in
$(\OO/\fff)^\times$ extends to this group. Its product with
$(z/|z|)^{e_0}$ gives a Hecke character on ideals prime to $\fff$.
Since every ideal is principal, the inducing character is the
$(k/e_0)$-th power of this character times a finite-order character.
Thus for $V=\max\{|k|/e_0,|\Ima s|\}$ sufficiently large we may apply
Coleman's region \cite{Coleman} in the form of
\cite[Theorem~2.5]{K}, taking the conjugate character if necessary.
The denominator there satisfies
\[
 \max\{\log(2\N\fff),(\log V)^{\frac{2}{3}}(\log\log V)^{\frac{1}{3}}\}
 \ll_{C,C'} L^{\frac{2}{3}}(\log L)^{\frac{1}{3}}
 =o(L^{\frac{3}{4}}).
\]

For bounded $V$ we still require uniformity in $\fff$. Omit the Euler
factor at $(1+\ii)$ if it is present. Every odd ideal has a unique
generator congruent to $1$ modulo $(1+\ii)^3$, since the four units
represent the four invertible classes modulo $(1+\ii)^3$. These
generators are multiplicative. On them $\psi_k$ is a finite character
times $(z/|z|)^k$. Inflating the finite character to modulus $(8q)$
gives the incomplete $L$-function as a factor of the product in
\cite[Section~2.7, Lemma~2.12]{M}. The width of the region there is
\[
 \frac{c_1}{\log(8q(2+|\Ima s|)(2+|k|))}
 \gg\frac{1}{\log(2q)}\gg_C\frac{1}{\log(2L)}.
\]
Away from $s=1$ all the factors are holomorphic in this region.
At $s=1$ we use the nonvanishing of nonprincipal finite-order Hecke
$L$-functions when $k=0$. If $k\ne0$, then $\psi_k^2$ is
nonprincipal. For real $\sigma>1$ the trigonometric inequality
$3+4\cos\theta+\cos(2\theta)\ge0$ gives
\[
 \zeta_{\Q(\ii)}(\sigma)^3 |L(\sigma,\psi_k)|^4
                         |L(\sigma,\psi_k^2)|\ge1
\]
by the Euler products. Letting $\sigma$ decrease to one rules out
a zero at $1$. The only possible exceptional zero is
real and simple and occurs for a real character with $k=0$.

In either range the Siegel bound over $\Q(\ii)$
\cite[Lemma~3.1]{K} gives, for any such zero $\beta$ and fixed
$\nu>0$,
\[
 1-\beta\gg_\nu(\N\fff)^{-\nu}\ge q^{-2\nu}\ge L^{-2C\nu}.
\]
Taking $2C\nu<\frac{3}{4}$ excludes $\beta$ from the asserted region
for large $N$. The constant may be ineffective. The omitted Euler
polynomials have no zeros in $\Rea s>0$.

Put $\omega=L^{-\frac{7}{8}}$ and
\[
 Z_k(s)=L(s,\psi_k)
 \left(\frac{s-1}{s+1}\right)^{\1_{\{\psi_k\ {\rm principal}\}}}.
\]
Choose $C'>C+3$. For $|v|\le2X^{C+2}$ the branch of $\log Z_k$
continued from the right is holomorphic on the disc about
$s_0=1+2\omega+\ii v$ of radius $R=cL^{-\frac{3}{4}}/2$.
On the concentric disc of radius $\omega$, the Euler product and
the factor removing the pole give $|\log Z_k|\ll\log L$. Polynomial
growth in the conductor and height in fixed strips
\cite[Chapter~5]{IK} gives $\Rea\log Z_k\ll L$ on the larger disc.
By the Borel--Carath\'eodory theorem, $|\log Z_k|\ll L$ at radius
$R/2$. In the three-circles theorem the exponent of this last bound
at radius $4\omega$ is $\log 4/\log(R/(2\omega))\ll1/\log L$.
It follows that $|\log Z_k|\ll\log L$ for $|s-s_0|\le4\omega$.
Applying Cauchy's estimate on the smaller disc of radius $3\omega$
gives
\[
 |Z_k(s)|+|Z_k(s)|^{-1}
  +\left|\frac{Z_k'(s)}{Z_k(s)}\right|\ll L^{O(1)}
 \quad (1-\omega\le\Rea s\le1+2\omega,\ |\Ima s|\le2X^{C+2}).
\]

Write $\widehat W(s)=\int_0^\infty W(u)u^{s-1}\dd u$. By Mellin
inversion $A(P,k,t;G)$ is the integral along $\Rea s=1+2\omega$,
with measure $\dd s/(2\pi\ii)$, of
\[
 P^{s-1+\ii t}\widehat W(s)
 \begin{cases}
   \dfrac{1}{L(s+\ii t,\psi_k)},&G=\OOm,\\[5pt]
   -\dfrac{L'(s+\ii t,\psi_k)}{L(s+\ii t,\psi_k)},&G=\LLm.
 \end{cases}
\]
We truncate at heights $\pm X^{C+2}$ and move the contour to
$\Rea s=1-\omega$. The tails and the horizontal integrals are
negligible by repeated integration by parts in $\widehat W$.
For $G=\LLm$ and $\psi_k$ principal the residue at $1-\ii t$ is
$\widehat W(1-\ii t)$. The new vertical integral is
$\ll P^{-\omega}L^{O(1)}$, which proves \eqref{eq:pntproj} since
$\omega\log P\gg L^{\frac{3}{40}}$. For a sharp endpoint on a
M\"obius sum we smooth over relative width $L^{-B}$. Counting lattice
squares in the resulting annulus bounds the normalized change by
$\ll\|W\|_\infty(L^{-B}+P^{-\frac{1}{2}})$. We choose $B$ sufficiently
large in terms of $D$ and the bound for $\|W\|_\infty$, and apply
the smooth estimate to the new weight.

\subsection{Smooth sums}
To prove \eqref{eq:pairproj}, we sum over the four generators of
each ideal and divide by four. In each residue class modulo $(q)$
the normalized sum is, up to the factor $1/(4q^2)$ and the character
value, a normalized sum over a translated lattice of radius
$Z=\sqrt P/q$. On the rescaled annulus the phase is locally
$T_1\Rea(c\log z)$ with $|c|\asymp1$. The zero frequency in Poisson
summation vanishes by integration over the full annulus, since
$k\ne0$. When $T_1$ is smaller than a sufficiently small multiple of
$Z$, all other frequencies contribute $O_D(Z^{-D})$ by integration
by parts. For $T_1\gg Z$ there are $O((1+T_1/Z)^2)$ relevant dual
points. The Hessian of $\Rea f$ for holomorphic $f$ has determinant
$-|f''|^2$. Stationary phase in two dimensions therefore bounds each
integral by $O(L^{O(1)}T_1^{-1})$, proving the case $j=0$.

We give the differencing argument for $T_1\gg Z$. On a small disc
a difference with shift $h$ has height $T_1|h|/Z$. After division
by this height the phase is the real part of a small holomorphic
perturbation of a nonzero constant times $z^{-1}$. Further differences
give successive negative integral powers. Indeed, the difference
quotient is an integral of the derivative along the segment joining
the two arguments. For a fixed number of differences we may choose
nested discs in advance, so that the derivative bounds and
nondegeneracy are uniform in the directions of the shifts and in
their lengths up to a sufficiently small multiple of $Z$.

Suppose the normalized bound at height $H_1\gg Z$ for the
differenced sum is $(H_1/Z)^{2u}Z^{2v-2}$ up to powers of $L$.
Averaging over integral shifts in a square of side $U$ and applying
Cauchy--Schwarz bounds the square of the original normalized sum by
\[
 \ll L^{O(1)}
   \left\{U^{-2}+\left(\frac{T_1U}{Z^2}\right)^{2u}Z^{2v-2}\right\}.
\]
For $T_1|h|/Z$ below a small multiple of $Z$, nonstationary phase
gives $(1+T_1|h|/Z)^{-4}$ up to powers of $L$. This is summable over
$h$ and contributes to the first term. At heights comparable to $Z$
we may use the initial stationary phase estimate. Balancing the two
terms takes
\[
 (u,v)\longmapsto
 \left(\frac{u}{2+2u},\frac{1+u+v}{2+2u}\right).
\]
The balancing value $U=(Z^{1-v}(Z^2/T_1)^u)^{1/(1+u)}$ is $o(Z)$,
and if it is less than one the trivial bound suffices. Starting with
$(\frac{1}{2},\frac{1}{2})$ and iterating $j$ times gives
\eqref{eq:pairproj}, since $q\le L^C$.

For longer sums we use a second moment. Let $M=X^\kappa$, where
$\frac{1}{3}\le\kappa<\frac{10}{27}$, and let $|t|\ll X^{\frac{1}{200}}$.
For $P\ge M$ and each fixed $D>0$ we have
\begin{equation}\label{eq:duallong}
 \sum_{0<|k|\le M}^{\ad}|A(P,k,t;1)|^2
          \ll L^{O(1)}\frac{M}{P}+O_D(X^{-D}).
\end{equation}
Indeed, $|t|=o(\sqrt P/q)$. On a dyadic interval $|k|\asymp J$ below
a sufficiently small multiple of $\sqrt P/q$ we may therefore use
nonstationary phase as above. For larger $J$, Poisson summation in
each residue class restricts the dual vectors $v$ to
$\N v\asymp R_2=q^2J^2/P$, up to a rapidly decreasing error. The
residue class contributes a phase depending on $v$ alone. Rotating
$v$ to the first coordinate axis and rescaling by
$r=|v|\sqrt P/(qJ)$ gives the factor $\exp(\ii k\arg v)r^{2\ii t}$
times
\[
 \frac{1}{r^2}\int_{\R^2} W\left(\frac{|x|^2}{r^2}\right)
   |x|^{-2\ii t}\exp(\ii k\arg x-2\pi\ii Jx_1)\dd x .
\]
Here $r\asymp1$ and $|t|/J=o(1)$. Stationary phase bounds the integral
and any fixed number of its $r$-derivatives by $O(L^{O(1)}/J)$.
Fourier inversion in $\log r$ thus separates $k$ and $v$, with
coefficients bounded by $\ll L^{O(1)}J^{-1}(1+|\xi|)^{-2}$ at
frequency $\xi$. Applying the logarithmic form of \eqref{eq:lsangle}
with $j=1$ to the dual angular sum and integrating in $\xi$ gives
\[
 \sum_{|k|\asymp J}^{\ad}|A(P,k,t;1)|^2
 \ll L^{O(1)}\frac{(J+R_2)R_2}{J^2}
 \ll L^{O(1)}\frac{J}{P},
\]
where we used $J\ll M\le P$ and $q\le L^C$. The sum over dyadic
$J$ gives \eqref{eq:duallong}.

\subsection{Products of prime and M\"obius sums}
\begin{prop}\label{prop:project}
Let $M=X^\kappa$ with $\frac{1}{3}\le\kappa<\frac{10}{27}$.
Consider a fixed number of smooth sums as in \eqref{eq:pntproj},
with a common finite character $\chi$ modulo $(q)$, $q\le L^C$,
and $G_i=\OOm$ or $\LLm$. Suppose that $P_i\ge X^\gamma$,
$|t_i|\le X^{\frac{1}{200}}$ and
\[
 M^{\frac{27}{10}+\eta}\le U=\prod_iP_i\ll X,
\]
where $\gamma,\eta>0$ are fixed. Then for every fixed $D>0$ we have
\begin{equation}\label{eq:prodproj}
 \sum_{0<|k|\le M}^{\ad}\prod_i|A(P_i,k,t_i;G_i)|\ll_D L^{-D}.
\end{equation}
\end{prop}

\begin{proof}
Let $X_0\asymp X$ exceed all norms in the supports. We use
Heath-Brown's identity \cite{HB} on ideals with
$m_0=\OOm\1_{\N\le X_0^{1/h}}$. For $\N\aaI\le X_0$ we have
\[
 \OOm=\sum_{j=1}^h(-1)^{j-1}\binom hj m_0^{*j}*\mathbf1^{*(j-1)},
 \qquad \LLm=\OOm*\log\N,
\]
since $(\1_{\aaI=(1)}-m_0*\mathbf1)^{*h}$ vanishes in this range.
Choose a fixed $h>120$. As $M\ge X^{\frac{1}{3}}$, all the $m_0$
factors have length at most $M^{\frac{1}{40}}$, even after a smooth
dyadic subdivision.

We insert these identities and separate the original cutoffs by
Mellin inversion. The product of the dyadic lengths is $\asymp U$.
There are $L^{O(1)}$ choices of lengths and the absolute integrals
of the Mellin transforms are $L^{O(1)}$. We may truncate the additional
imaginary parameters at $X^{\frac{1}{200}}$ by repeated integration
by parts. Let $n_0$ bound the number of factors and choose $\eps>0$
with $n_0\eps<\eta/4$.

Suppose an $m_0$ factor has length at least $M^\eps$. By
\eqref{eq:pntproj} with the additional interval restriction, it is
$\ll_B L^{-B}$ for every fixed $B>0$ on the nonzero frequencies.
The product $V$ of the remaining lengths satisfies
\[
 V\gg M^{\frac{27}{10}+\eta-\frac{1}{40}},
 \qquad \frac{27}{10}-\frac{1}{40}=\frac{107}{40}>\frac{8}{3}.
\]
We show that the sum over $k$ of the absolute product of the
remaining factors is $L^{O(1)}$. For any group of length $V_1$,
the coefficients of the product are bounded by a divisor function
of fixed order times a power of $L$. Its second moment over $k$
is therefore $\ll L^{O(1)}(1+M/V_1)$ by \eqref{eq:lsangle}.

If we can form two groups of lengths at least $M$, the assertion
follows by Cauchy--Schwarz. Otherwise a factor of length $P\ge M$
must satisfy $P>V/M$ and is smooth. Applying \eqref{eq:pairproj}
with $j=0$ to it and Cauchy--Schwarz to the complementary product
gives
\[
 \ll L^{O(1)}\frac{M}{P}\sqrt M\left(\frac{MP}{V}\right)^{\frac{1}{2}}
 \ll L^{O(1)}\frac{M^{\frac{5}{2}}}{V}.
\]
If all lengths are below $M$, multiply them successively until the
product first reaches $M$. The lengths before and after the last
factor included have products less than $M$, so this factor has
length $P>V/M^2$ and is smooth. Applying \eqref{eq:pairproj} with
$j=1$ to it and the second moment bound to the two other products
gives
\[
 \ll L^{O(1)}\frac{M^{\frac{1}{3}}}{\sqrt P}
             \left(\frac{M^2P}{V}\right)^{\frac{1}{2}}
 =L^{O(1)}\frac{M^{\frac{4}{3}}}{\sqrt V}.
\]
Both estimates save a fixed power of $M$. We now take $B$
sufficiently large in terms of $D$ and the fixed parameters.

It remains to consider the case when every $m_0$ factor has length
less than $M^\eps$. Estimating all factors shorter than $M^\eps$
trivially introduces at most a power of $L$. The retained factors
are smooth and the product $U_{\rm ret}$ of their lengths exceeds
$M^{\frac{27}{10}+\frac{\eta}{2}}$. Fix $\delta_1>0$ sufficiently
small in terms of $\eta$. If one length $P$ is at least
$M^{1+\delta_1}$, Cauchy--Schwarz, \eqref{eq:duallong} and the large
sieve for the complementary product give
\[
 \ll L^{O(1)}\left(\frac{M}{P}+\frac{M^2}{U_{\rm ret}}\right)^{\frac{1}{2}}
       +O(X^{-2}).
\]
This saves a fixed power of $M$.

Otherwise, with $M'=M^{1+\delta_1}$, all the retained lengths are
at most $M'$ and $U_{\rm ret}>(M')^{\frac{27}{10}+\frac{\eta}{8}}$.
For each of these factors we take $j$ so that $(j+2)\eps>2$ in
\eqref{eq:pairproj}. Since $T_1\ll M$, this gives a pointwise power
saving throughout the original set of admissible $0<|k|\le M$.
We apply \Tref{thm:pack} with parameter $M'$ on this set, choosing
one generator per ideal and incorporating the finite characters
and norm twists in the coefficients. The resulting power saving
absorbs the logarithmic factors from the subdivision and Mellin
inversion, proving \eqref{eq:prodproj}.
\end{proof}

\subsection{Primes in narrow sectors}\label{sec:sector}

\begin{proof}[Proof of \Tref{thm:sector}]
Choose $\frac{1}{3}\le\kappa<\frac{10}{27}$ with
$\kappa>\frac{10}{27}-\eps$, and put $M=X^\kappa$. We majorize
and minorize the characteristic functions of the arc and of the norm
interval by smooth functions with relative transition widths $L^{-A-4}$.
The angular Fourier coefficients are
\[
 \ll_j\Delta L^{C_j}(1+|k|\Delta)^{-j}.
\]
Since $M\Delta$ exceeds a fixed positive power of $X$, we may truncate
at $|k|\le M$ with a negligible error. On replacing the prime
indicator by $\LLm/\log\N$, the total contribution of higher prime
powers and inert prime ideals is $O(\sqrt X L^4)$. For $k\ne0$ we
apply \Pref{prop:project} with a single factor of length $X$,
$q=1$ and $t=0$. We may take any $0<\eta<\frac{1}{\kappa}-\frac{27}{10}$.
The factor $1/\log\N$ is included in the radial weight. We absorb the
logarithmic losses in \eqref{eq:prodproj} by increasing its precision.
The zero frequency in \eqref{eq:pntproj} gives the stated integral,
with factor $4\Delta/(2\pi)$ from the four generators of each ideal.
The errors from the transition intervals and prime powers are
$\ll_{A,\eps}\Delta XL^{-A}$.
\end{proof}

\section{Multiplicative weights in a rectangle}\label{sec:block}

For an ideal $\aaI$ of $\OO$, let $\aaI_p$ denote its part supported
on the prime ideals above the rational prime $p$. We consider weights
\begin{equation}\label{eq:Fclass}
 F(\aaI)=\prod_p F_p(\aaI_p),\qquad F_p(1)=1,\qquad
 |F_p(\aaI_p)|\le1,\qquad
 F_p(\ppI)=w\quad(\N\ppI=p>L^{C_0}),
\end{equation}
where $C_0>0$ is fixed and $|w|\le1$ is independent of $p$.
Writing $t=\N\aaI$, we shall apply \eqref{eq:Fclass} to
\[
 z^{\Omega(t)}\xi^{v_2(t)}\quad\text{and}\quad
 \mu^2(t)z^{\omega(t)}\xi^{v_2(t)}
 \qquad (|z|,|\xi|\le1).
\]
Here $\Omega$ counts prime factors with multiplicity, $\omega$ counts
distinct prime factors and $v_2$ is the $2$-adic valuation. Both
weights have $w=z$. At $\xi=1$ and $z=-1$ they give $\lambda(t)$ and
$\mu(t)$, respectively. Grouping all prime ideals above $p$ together
allows the squarefree condition to be imposed on the rational norm.

Let $W$ be smooth, supported in $[N,2N]\times[0,H]$, and suppose that
\[
 N^iH^j\|\partial_x^i\partial_y^jW\|_\infty\ll_{i,j} L^{C_{i,j}}
 \qquad (i,j\ge0)
\]
for fixed $C_{i,j}$. Define
\[
 \mathcal W(t)=\frac{1}{2\pi}\int_0^{2\pi}
        W(\sqrt t\cos\theta,\sqrt t\sin\theta)\dd\theta.
\]
For $\aaI=(\alpha)$ and $U_q=(\OO/(q))^\times$, put
\[
 Z_{h,q}(\aaI)=\frac{1}{|U_q|}\sum_{b\in U_q}
       e\left(\frac{h\Ima(\alpha b)}{q}\right),\qquad Z_{h,1}(\aaI)=1 .
\]
Multiplication by a unit modulo $(q)$ permutes $U_q$, so $Z_{h,q}$
depends only on $\prod_{p\mid q}\aaI_p$.

\begin{prop}\label{prop:offrect}
Let $\eps,A,C>0$ be fixed. For $N^{\frac{7}{27}+\eps}\le H\le N$,
$q\le L^C$ and $h\in\Z$, we have
\begin{equation}\label{eq:offrect}
 \sum_{n,m\in\Z} F((n+\ii m))W(n,m)e\left(\frac{hm}{q}\right)
 =4\sum_{\aaI} F(\aaI)Z_{h,q}(\aaI)\mathcal W(\N\aaI)
       +O_{A,C,\eps}(NHL^{-A}).
\end{equation}
The estimate is uniform for weights satisfying \eqref{eq:Fclass}
and for $W$ with the indicated derivative bounds, with the implied
constant also depending on $C_0$ and these bounds.
\end{prop}

The factor $4$ is the number of generators of an ideal. Since $W$
is supported on the positive real side of the plane, we have
\[
 \mathcal W(t)=\frac{1}{2\pi}\int_0^{\sqrt t}
           W(\sqrt{t-y^2},y)\frac{\dd y}{\sqrt{t-y^2}} .
\]
In particular, for any continuous density $D(t)$, the substitution
$t=x^2+y^2$ gives
\[
 4\int_0^\infty \mathcal W(t)D(t)\dd t
 =\frac{4}{\pi}\int_0^H\int_N^{2N}W(x,y)D(x^2+y^2)\dd x\dd y.
\]

\subsection{Prime factors of small norm}

Put $K_0=N/H$. Since $K_0\le X^{\frac{10}{27}-\frac{\eps}{2}}$,
we may fix $\frac{1}{3}\le\kappa<\frac{10}{27}$ such that
$M=X^\kappa\ge K_0 X^\eta$ for some $\eta>0$. Let $Y=X^\gamma$
with $\gamma>0$ sufficiently small that
\[
 1-2\gamma>\frac{27}{10}\kappa,\qquad
 1-4\gamma>\frac{8}{3}\kappa,\qquad
 3\gamma<\frac{\kappa}{40}.
\]
For an ideal supported above $p\le Y$ with $\N\aaI_p\le Y^2$,
arrange the nontrivial $\aaI_p$ in decreasing order of $p$.
Multiply successive parts until the norm first reaches $Y$, and
repeat the construction with the remaining parts. The last product
of norm less than $Y$ may be the unit ideal. Write $p_{\min}(\bbI)$
and $p_{\max}(\bbI)$ for the least and greatest prime divisors of
$\N\bbI$ when $\bbI\ne(1)$. Each complete block $\bbI$ satisfies
\begin{equation}\label{eq:block}
 \begin{gathered}
 Y\le\N\bbI\le Y^3,\qquad
 \frac{\N\bbI}{\N\bbI_{p_{\min}(\bbI)}}<Y,\\
 p\mid\N\bbI\quad\Longrightarrow\quad p\le Y,\quad\N\bbI_p\le Y^2 .
 \end{gathered}
\end{equation}
These conditions, together with
$p_{\min}(\bbI)>p_{\max}(\bbI')$ for consecutive nonempty blocks,
characterize the decomposition. Each block carries its own weight
$F(\bbI)$.

\begin{lem}\label{lem:blockpnt}
Let $\chi$ and $\psi_k$ be as in \isec{sec:proj}, with $q\le L^C$
and $k$ admissible. Let $V$ be a smooth cutoff as in that section.
If $k\ne0$ or $\chi$ is nonprincipal, then for the complete blocks
$\bbI$ in \eqref{eq:block} and every fixed $B>0$ we have
\[
 \sum_{\bbI}
 F(\bbI)\psi_k(\bbI)V\left(\frac{\N\bbI}{P}\right)
 (\N\bbI)^{\ii t_0}p_{\max}(\bbI)^{\ii t_1}
                p_{\min}(\bbI)^{\ii t_2}
 \ll_B P L^{-B}
\]
uniformly for $|k|,|t_0|,|t_1|,|t_2|\le X^C$.
\end{lem}

\begin{proof}
Put $Z_1=\exp((\log X)^{\frac{19}{20}})$. If the sum is nonempty,
$P\gg Y$. Rankin's method bounds the number of blocks with
$p_{\max}(\bbI)\le Z_1$ by
\[
 \ll P^{1-1/\log Z_1}\prod_{p\le Z_1}
             (1-p^{-1+1/\log Z_1})^{-2}
 \ll PL^{O(1)}\exp(-c(\log X)^{\frac{1}{20}}).
\]
We may also omit blocks whose largest prime factor occurs more
than once in the norm. There are $\ll P/Z_1$ ideals of norm
$\asymp P$ divisible in norm by $p^2$ for some $p>Z_1$,
since each such ideal has a divisor
of norm $p^2$ and there are at most three choices for this divisor
at each $p$.

For the remaining blocks write $\bbI=\bbI'\ppI$, where
$\N\ppI=p=p_{\max}(\bbI)>Z_1$. Fixing $\bbI'$ restricts $p$ to
an interval by \eqref{eq:block} and the ordering of the primes.
The weight of $\ppI$ is $w$, and its twists combine into one
imaginary power of $p$ of height $O(X^C)$. This also holds for
$\bbI'=(1)$, when $p_{\min}(\bbI)=p$.
On each dyadic interval $[P',2P']$ with $P'\ge Z_1$ we smooth the two
endpoints over relative distances $L^{-D}$, with $D$ sufficiently
large in terms of $B$ and the cutoff bounds. The transition intervals
contain $O(P'L^{-D}+\sqrt{P'})$ ideals. We apply \eqref{eq:pntproj}
with $G=\LLm$, dividing the smooth weight by the logarithm of the norm.
The inert primes and higher prime ideal powers so introduced contribute
$O(\sqrt{P'}L^{O(1)})$. Since $P'\gg Z_1$, these errors are admissible
and \eqref{eq:pntproj} has no main term. The sum over $\bbI'$ now
follows from $\sum_{\N\bbI'\ll P}(\N\bbI')^{-1}\ll L$, on increasing
the precision in \eqref{eq:pntproj}.
\end{proof}

\subsection{Separation of the variables}

\begin{proof}[Proof of \Pref{prop:offrect}]
Write $(n+\ii m)=\ddI\aaI'$ with
$\ddI=\prod_{p\mid q}\big((n+\ii m)\big)_p$ and $(\aaI',(q))=1$.
Then $F((n+\ii m))=F(\ddI)F(\aaI')$.
We first perform the same truncations on the lattice sum and on
the ideal sum in \eqref{eq:offrect}. For an ideal of norm $d\ll X$
the number of its multiples in the rectangle is
\[
 \ll\frac{NH}{d}+\frac{N}{\sqrt d}.
\]
This follows by counting points in a rotated square lattice of spacing
$\sqrt d$. In the ideal sum the corresponding bound, before inserting
$W$, is $O(X/d)$. The angular support has length $O(1/K_0)$, so
$\mathcal W(t)\ll L^{C_{0,0}}/K_0$. Thus the ideal sum admits the
same bound as the lattice sum up to the supremum norm of the cutoff.

There are at most $(O(L))^{O(\log L)}=X^{o(1)}$ possibilities for
$\ddI$ of norm $\ll X$. The preceding bounds allow us to discard
$\N\ddI>Y$ with a power saving. We retain throughout the condition
$(\aaI',(q))=1$. We omit ideals $\aaI'$ having a part of norm $p^v$ with
$p>Y$, $v\ge2$, or with $p\le Y$, $p^v>Y^2$. In fact the more general
exceptional set on which $p^v\Vert\N\aaI'$ for some $v\ge2$ with
$p^v>Y$ has size
\[
 \ll L^{O(1)}\left(\frac{NH}{\sqrt Y}+N\right)
\]
in the rectangle, with the corresponding estimate for the angularly
weighted ideal sum. Indeed there are at most $v+1$ ideals of norm
$p^v$ and
\[
 \sum_{\substack{v\ge2\\Y<p^v\ll X}}(v+1)p^{-v/2}\ll L^{O(1)},
 \qquad p^{-v}\le Y^{-\frac{1}{2}}p^{-v/2}\quad(p^v>Y).
\]
This power saving persists under a factor $X^{o(1)}$.

We may now decompose the part of $\aaI'$ above $p\le Y$ as in
\eqref{eq:block}. The remaining $r$ factors are prime ideals of
distinct rational prime norms $p>Y$, which we sum in all orders with
coefficient $w^r/r!$. Both $r$ and the number of blocks are
$O_\gamma(1)$. We smooth the lower bound $p>Y$ to the right over
a relative interval of width $L^{-D}$. The sum of the reciprocal
norms of the ideals in this interval is $\ll L^{-D}+Y^{-\frac{1}{2}}$,
and the lattice boundary term is $\ll N\sqrt Y$. Since
$\sqrt Y/H$ saves a fixed power of $N$, we obtain any prescribed
logarithmic accuracy by choosing $D$ large enough. We next replace
the prime indicator on each of these factors by $\LLm/\log\N$ and
drop the distinctness condition. Repeated rational primes, inert
prime ideals and higher prime ideal powers all belong to the more
general exceptional set just estimated. This includes a prime power
of norm exceeding $Y$ lying above $p\le Y$, even if it has a common
prime divisor with a block. The number of representations of a fixed
ideal as a product of the bounded number of factors is $X^{o(1)}$.
All errors so far are therefore $O_A(NHL^{-A})$ on each side of
\eqref{eq:offrect}.

Fix a generator $\alpha$ of $\ddI$ and write $n+\ii m=\alpha b$.
On the unit group $U_q$ we have
\[
 e\left(\frac{h\Ima(\alpha b)}q\right)
 =\sum_{\chi\bmod(q)}c_\chi(\alpha)\chi(b),\qquad
 c_\chi(\alpha)=\frac{1}{|U_q|}\sum_{a\in U_q}
     e\left(\frac{h\Ima(\alpha a)}q\right)\overline{\chi(a)}.
\]
There are at most $q^2$ characters and $|c_\chi(\alpha)|\le1$.
We expand $W$ in the angle $\theta$ of $\alpha b$ and in
$\log(\N(\alpha b)/X)$, using the phases
$\exp(\ii k\theta)(\N(\alpha b)/X)^{-\ii t}$. The corresponding
coefficients satisfy
\[
 \ll_j\frac{L^{O_j(1)}}{K_0}
             \left(1+\frac{|k|}{K_0}+|t|\right)^{-j}.
\]
Indeed the derivatives in $K_0\theta$ and in the logarithmic radial
variable are bounded by fixed powers of $L$ on the support. Since
$M/K_0\ge X^\eta$, repeated integration by parts permits restriction
to $|k|\le M$, $|t|\le X^{\frac{1}{400}}$ with an error smaller than any
prescribed negative power of $X$.

Summing over the four generators of $\aaI'$ gives zero unless
$\chi(\ii)\ii^k=1$. In the admissible cases the twist on $\aaI'$
is $\psi_k$. When $k=0$ and $\chi$ is principal, $c_\chi(\alpha)$
is exactly $Z_{h,q}(\ddI\aaI')$, without any coprimality assumption
on $h,q$. Fourier inversion in the radial variable gives
$\mathcal W(\N(\ddI\aaI'))$. Thus this term is the truncated ideal
sum in \eqref{eq:offrect}, including the factor $4$. The errors in
restoring the original weights were estimated before the expansion
and hence are independent of the number of frequencies.

For the other terms we partition the norms smoothly into dyadic
intervals, retaining only tuples of lengths whose product, including
$\N\ddI$, is $\asymp X$. To separate consecutive nonempty blocks we
apply Fourier inversion to a smooth function of $\log p-\log p'$,
where $p$ is the least prime of the first block and $p'$ the greatest
prime of the next. The function vanishes on $(-\infty,0]$, equals
one on $[(2X)^{-1},2\log X]$ and is cut off smoothly thereafter.
This tests $p>p'$ exactly. Its Fourier transform is
$\ll\min(\log X,|s|^{-1},X|s|^{-2})$, by the bounds for the first
two derivatives in $L^1$. Its absolute integral is $O(\log X)$,
and further integrations by parts permit truncation at $|s|\le X^4$.
These extra imaginary powers occur only on the extreme prime factors
of the blocks, so the large prime factors retain the common norm
twist of height at most $X^{\frac{1}{400}}$.

We normalize each factor by its norm length. If $k=0$ and $\chi$ is
nonprincipal, we use \Lref{lem:blockpnt} on a complete block, or
\eqref{eq:pntproj} on a large prime factor if there is no complete
block. In the latter case $\N\ddI$ times the norm of the last block
is at most $Y^2$, so at least one large prime factor occurs. The other
normalized sums are bounded by fixed powers of $L$.

Suppose $k\ne0$. In the absence of a complete block the product of the
large prime lengths is $\gg X/Y^2>M^{\frac{27}{10}+\eta_1}$ for
some fixed $\eta_1>0$ and large $X$. Each length is $\gg Y$, so
we may apply \eqref{eq:prodproj} with $\gamma/2$ in place of $\gamma$,
absorbing the reciprocal logarithm on each prime factor into its
smooth weight. The last block contributes $O(1)$ in absolute value
after normalization.

If there is a complete block, we apply \Lref{lem:blockpnt} to one
such block, obtaining $O_B(L^{-B})$ uniformly in $k$. To sum the
remaining absolute products over $k$, expand the large prime factors
by the short convolution in the proof of \Pref{prop:project}.
Choose the order of that identity greater than $120$, so each
truncated M\"obius factor has length at most $M^{\frac{1}{40}}$. The other
blocks, including the last, also have lengths $\ll M^{\frac{1}{40}}$ by the
choice of $\gamma$. Their coefficients are bounded. The additional
Mellin transforms have $L^1$ norms bounded by fixed powers of $L$
and may be truncated at height $X^{\frac{1}{200}}$ as in \Pref{prop:project}.
The product $V$ of the remaining lengths
satisfies
\[
 V\gg \frac{X}{Y^4}>M^{\frac{8}{3}+\eta_2}
\]
for some fixed $\eta_2>0$. If two groups of lengths at least $M$
can be formed, Cauchy--Schwarz and the logarithmic large sieve
\eqref{eq:lsangle} bound the sum by $L^{O(1)}$. Otherwise, if
one length $P$ is at least $M$, then $P>V/M$ and the factor is
smooth. Applying \eqref{eq:pairproj} with $j=0$ to this factor and
the large sieve to the complement gives $\ll L^{O(1)}M^{\frac{5}{2}}/V$.
If all lengths are less than $M$, multiply them successively until
the product first reaches $M$. The last factor included has length
$P>V/M^2$ and hence is smooth. Using \eqref{eq:pairproj} with $j=1$
for this factor and the second moment for the two products before
and after it gives $\ll L^{O(1)}M^{\frac{4}{3}}/\sqrt V$. Thus in each case
the sum over nonzero $k$ of the remaining absolute products is
$\ll L^{O(1)}$.

Removing the normalizations introduces a factor $\ll X/\N\ddI$.
The radial integral contributes $\ll L^{O(1)}/K_0$, while the
number of dyadic choices and characters and the absolute integrals
used to separate the blocks are all $L^{O(1)}$. Finally,
\[
 \sum_{\ddI:\,p\mid\N\ddI\ \Rightarrow\ p\mid q}\frac{1}{\N\ddI}
 =\prod_{p\mid q}\prod_{\ppI\mid(p)}
       \left(1-\frac{1}{\N\ppI}\right)^{-1}\ll L^{O(1)}.
\]
Since $X/K_0=NH$, choosing $B$ sufficiently large in the preceding
estimates proves \eqref{eq:offrect}.
\end{proof}

\subsection{Restrictions on the ordinate}

For $a\bmod q$, averaging \eqref{eq:offrect} against $e(-ha/q)$
over $h\bmod q$ imposes $m\equiv a\bmod q$ and replaces $Z_{h,q}$
by
\begin{equation}\label{eq:APzero}
 Z_{a;q}^{\rm AP}(\aaI)
 =\frac{1}{q}\sum_{h\bmod q}e\left(-\frac{ha}q\right)Z_{h,q}(\aaI)
 =\frac{\#\{b\in U_q:\Ima(\alpha b)\equiv a\bmod q\}}{|U_q|},
 \qquad \aaI=(\alpha).
\end{equation}
In particular, if $(\aaI,(q))=1$ this coefficient is
\[
 Z_{a;q}^{\rm AP}(\aaI)
   =\frac{1}{q}\prod_{p\mid q}\frac{1-\rho_a(p)/p}{h_p},
 \qquad h_p=\left(1-\frac{1}{p}\right)
             \left(1-\frac{\chi_{-4}(p)}p\right),
\]
where $\chi_{-4}$ is the nonprincipal character modulo $4$ and
$\rho_a(p)=\#\{x\bmod p:x^2+a^2\equiv0\bmod p\}$.
Indeed $|U_q|=q^2\prod_{p\mid q}h_p$, and the number of units of
ordinate $a$ is $q\prod_{p\mid q}(1-\rho_a(p)/p)$ by the Chinese
remainder theorem.

For intervals $I\subset[N,2N]$ and $J\subset[0,H]$, we may take
$W$ to approximate $\1_{I\times J}$ from within, with transitions of
widths $NL^{-D}$ and $HL^{-D}$, respectively. For $|F|\le1$ the
resulting change in the lattice sum is $\ll NHL^{-D}+N+H$, uniformly
in the endpoints and the residue class. This bound also holds if
one side is shorter than twice its transition width and we take
$W=0$. The corresponding change in area is $\ll NHL^{-D}$.

\section{The distribution in a rectangle}\label{sec:rectexp}

For an interval $I\subset[N,2N]$ let $C_j^{\rm av}(I,H)$ count the
pairs $(n,m)\in\Z^2$ with $n\in I$, $1\le m\le H$ and
$\Omega(n^2+m^2)=j$. Write $C_{j,a}^{\rm av}(I,H)$ for the count
with the additional condition $v_2(n^2+m^2)=a$. The prime above $2$
gives the first pole of the Euler product for the main term.
We therefore keep its multiplicity as a separate variable in the
calculation of the main term.

\subsection{The Euler product}
For $d=\N\aaI$ and $|z|,|u|\le1$, consider the weights
\[
 F_{z,u}(\aaI)=z^{\Omega(d)}u^{v_2(d)},\qquad
 F^*_{z,u}(\aaI)=\mu^2(d)z^{\omega(d)}u^{v_2(d)}.
\]
Both satisfy \eqref{eq:Fclass} with $w=z$. Write $F$ for either
weight and put
\[
 S_F(I,H)=\sum_{m\le H}\sum_{n\in I\cap\Z} F((n+\ii m)).
\]
For $K=\Q(\ii)$, let
\[
 h_p(s)=\prod_{\ppI\mid(p)}\big(1-(\N\ppI)^{-s}\big),\qquad
 D_{p,F}(s)=\sum_{\bbI:\,\bbI_p=\bbI}\frac{F(\bbI)}{(\N\bbI)^s},
\]
where the unit ideal is included in the sum. For $F=F_{z,u}$
unique factorization of ideals gives
\begin{equation}\label{eq:rectlocal}
 D_{p,F}(s)=
 \begin{cases}
 (1-u z2^{-s})^{-1},&p=2,\\
 (1-zp^{-s})^{-2},&p\equiv1\pmod4,\\
 (1-z^2p^{-2s})^{-1},&p\equiv3\pmod4.
 \end{cases}
\end{equation}
For $F=F^*_{z,u}$ the three factors are $1+u z2^{-s}$,
$1+2zp^{-s}$ and $1$, respectively.

For $\Rea s>1$ we have
\begin{align}
 \frac{4}{\pi}\sum_{\aaI}\frac{F(\aaI)}{(\N\aaI)^s}
   &=(s-1)^{-z}\mathcal H_F(s),\label{eq:rectseries}\\
 \mathcal H_F(s)
   &=\frac{4}{\pi}\big((s-1)\zeta_K(s)\big)^z
       \prod_p\big\{h_p(s)^zD_{p,F}(s)\big\}.
       \label{eq:rectregular}
\end{align}
The powers are defined by continuation from positive real bases for
$s>1$. At a split prime the terms of degree one in $p^{-s}$ cancel
in the factor in braces. At an inert prime there is no such term.
Thus for $\sigma=\Rea s\ge\sigma_0>\frac{1}{2}$ the factors at odd primes
are $1+O_{\sigma_0}(p^{-2\sigma})$, uniformly in $z$ and $u$.
In particular $\mathcal H_F$ is holomorphic in a fixed disc about $1$,
where it and each of its fixed derivatives are bounded uniformly.
At $s=1$ the residue $\frac{\pi}{4}$ of $\zeta_K$ gives
\[
 \mathcal H_F(1)=\left(\frac{\pi}{4}\right)^{z-1}
       \prod_p\big\{h_p(1)^zD_{p,F}(1)\big\}.
\]
Here $h_p(1)D_{p,F}(1)$ is the mean of $F_p$ for a point chosen
with Haar probability measure on $\Z_p[\ii]$. Indeed, the probability
that its $p$-part is $\bbI$ equals $h_p(1)/\N\bbI$.

Write $\mathcal H_{\rm av}(s,z,u)=\mathcal H_{F_{z,u}}(s)$
and omit $u$ when it equals one. Restricting to odd norms gives
\begin{equation}\label{eq:rectodd}
 \mathcal H_{\rm av}^{(2)}(s,z)
   =\mathcal H_{\rm av}(s,z,0)
   =(1-z2^{-s})\mathcal H_{\rm av}(s,z).
\end{equation}
For each $R<3$ this function is holomorphic for $|z|\le R$ and
$s$ in a sufficiently small disc about $1$. Indeed the first
remaining denominator that can vanish at $s=1$ is $1-z^2/9$,
and the estimate for the product over large primes holds uniformly
on $|z|\le R$. Restoring the denominator $1-u z2^{-s}$ shows that
$\mathcal H_{\rm av}(s,z,u)$ is holomorphic on a neighbourhood of
$|z|,|u|\le1$ for $s$ near $1$.

\subsection{The expansion}
For $t>1$ and a positive integer $J$ define
\begin{equation}\label{eq:rectdensity}
 \mathcal D_F^{[J]}(t)=
 \sum_{\nu=0}^{J-1}
   \frac{\mathcal H_F^{(\nu)}(1)}{\nu!\,\Gamma(z-\nu)}
                 (\log t)^{z-1-\nu}.
\end{equation}
The derivatives are with respect to $s$, and $1/\Gamma$ denotes
the entire reciprocal gamma function. For $F=F_{z,u}$ we also
write $\mathcal D_{\rm av}^{[J]}(t,z,u)$, again omitting $u$
when it equals one.

\begin{prop}\label{prop:rectangle}
Let $A,\eps>0$ be fixed and $J>A$. Uniformly for
$N^{\frac{7}{27}+\eps}\le H\le N$ and $I\subset[N,2N]$ we have
\begin{align}
 C_j^{\rm av}(I,H)
  &=\int_0^H\!\int_I [z^j]\mathcal D_{\rm av}^{[J]}(x^2+y^2,z)
               \dd x\dd y+O_{A,\eps,J}(NH L^{-A}),\label{eq:rectmarginal}\\
 C_{j,a}^{\rm av}(I,H)
  &=\int_0^H\!\int_I [z^ju^a]\mathcal D_{\rm av}^{[J]}(x^2+y^2,z,u)
               \dd x\dd y+O_{A,\eps,J}(NH L^{-A})\label{eq:rectjoint}
\end{align}
for all integers $j\ge1$ and $a\ge0$.
\end{prop}

\begin{proof}
We shall prove for both weights, uniformly on $|z|=|u|=1$, that
\begin{equation}\label{eq:rectweighted}
 S_F(I,H)=\int_0^H\!\int_I\mathcal D_F^{[J]}(x^2+y^2)\dd x\dd y
              +O_{A,\eps,J}(NH L^{-A}).
\end{equation}
Take $D>A+1$. Smooth the indicator of $I\times[0,H]$ inwards over
distances $NL^{-D}$ and $HL^{-D}$ in the two coordinates, obtaining
a function $W$ between zero and one. Its partial derivatives of
orders $r,b$ are $\ll_{r,b}N^{-r}H^{-b}L^{D(r+b)}$. If $I$ has
length less than $2NL^{-D}$ we may take $W=0$. The boundary strips
contain $O(NH L^{-D}+N+H)$ lattice points. Since $|F|\le1$, their
contribution is $O(NH L^{-A})$.

We apply \Pref{prop:offrect} with $q=1$. For $t>0$ put
\[
 f_W(t)=\int_{\substack{0\le y\le H\\y^2<t}}
         \frac{W(\sqrt{t-y^2},y)}{2\sqrt{t-y^2}}\dd y .
\]
On the support of $W$ we have $x>0$, so at fixed $t=x^2+y^2$
the substitution $y=\sqrt t\sin\theta$ gives
$\dd\theta=\dd y/\sqrt{t-y^2}$. The angular average
$\mathcal W(t)$ is therefore $f_W(t)/\pi$. Each ideal has four
generators, whence the contribution of frequency zero gives
\begin{equation}\label{eq:rectzero}
 S_F(I,H)=\frac{4}{\pi}\sum_{\aaI} F(\aaI) f_W(\N\aaI)
           +O_{A,\eps}(NH L^{-A}).
\end{equation}
The function $f_W$ is supported on $[X,5X]$ and its integral is
$\iint W(x,y)\dd x\dd y\le NH$. Since $\sqrt{t-y^2}\asymp N$
on the support of the integrand, the derivatives of order $b$
of $f_W(Xv)$ are $\ll_b \frac{H}{N}L^{O_b(1)}$. Hence, for
$\frac{3}{4}\le\sigma\le2$,
\[
 \widehat f_W(s)=\int_0^\infty f_W(t)t^{s-1}\dd t
 \ll_b NH X^{\sigma-1}L^{O_b(1)}(1+|\Ima s|)^{-b}.
\]

By \eqref{eq:rectseries} the main term of \eqref{eq:rectzero} equals
\[
 \frac{1}{2\pi\ii}\int_{\Rea s=1+\frac{1}{\ell}}
       \widehat f_W(s)(s-1)^{-z}\mathcal H_F(s)\dd s .
\]
We truncate at height $T=L^B$ and shift to $\Rea s=1-h$, where
$h=\frac{c}{\log T}$. Here $B$ is sufficiently large and $c>0$ is a
sufficiently small absolute constant. We take $|\arg(s-1)|<\pi$
and encircle the cut from $1-h$ to $1$ by a Hankel contour of
inner radius $\frac{1}{\ell}$.

We record the bounds justifying this shift. The classical zero-free
region for $\zeta_K(s)=\zeta(s)L(s,\chi_{-4})$ shows that
$Z(s)=(s-1)\zeta_K(s)$ is holomorphic and nonzero on the discs
of radius $5h$ about $1+2h+\ii\tau$, $|\tau|\le T$. On each disc
$\Rea\log Z\ll\log T$ by polynomial growth in vertical strips.
At the centre $|\log Z|\ll\log T$ by the Euler product. The
Borel--Carath\'eodory theorem gives the latter bound on the disc
of radius $4h$. Together with \eqref{eq:rectregular} this yields
$|\mathcal H_F(s)|\ll T^{C}$ in the rectangle of integration for
an absolute $C$. On the initial line the series of absolute values
in \eqref{eq:rectseries} is $\ll\zeta_K(1+1/\ell)\ll L$.
Taking $b>C+4$ and then $B$ sufficiently large in the bound for
$\widehat f_W$ makes the tails and the horizontal integrals
$O_A(NH L^{-A})$. The new vertical integral satisfies
the same estimate by the factor $X^{-h}$.

On the Hankel contour we insert the integral for $\widehat f_W$ and
expand $\mathcal H_F(1+v)$ through degree $J-1$, with $v=s-1$.
The term of degree $\nu$ involves
\[
 \frac{1}{2\pi\ii}\int_{\rm Hankel}t^v v^{\nu-z}\dd v
   =\frac{(\log t)^{z-1-\nu}}{\Gamma(z-\nu)}
       +O_J\big(\exp(-h\ell/2)\big).
\]
This is Hankel's formula for the reciprocal gamma function after
extending both sides of the cut to $-\infty$, since $t\asymp X$.
The Taylor remainder is $O_J(|v|^J)$ in a fixed disc about zero.
Its integral for each $t$ is bounded by a constant times
\[
 \ell^{\Rea z-1-J}
   +\int_{1/\ell}^{h} t^{-r}r^{J-\Rea z}\dd r
     \ll_J L^{\Rea z-1-J}\le L^{-J}.
\]
Integrating against $f_W(t)$ gives the required error. Finally,
$\dd t=2x\dd x$ at fixed $y$, and hence
\[
 \int_1^\infty f_W(t)\mathcal D_F^{[J]}(t)\dd t
   =\iint W(x,y)\mathcal D_F^{[J]}(x^2+y^2)\dd x\dd y.
\]
The density is $O_J(1)$ on the rectangle for $|z|=|u|=1$.
Removing the smoothing now proves \eqref{eq:rectweighted}.

For $F=F_{z,u}$ both sides of the approximation are holomorphic
on a neighbourhood of the closed unit bidisc by \eqref{eq:rectodd}.
Cauchy's formula on $|z|=1$ with $u=1$ gives \eqref{eq:rectmarginal},
and on $|z|=|u|=1$ it gives \eqref{eq:rectjoint}. The absolute
values of the factors $z^{-j}$ and $u^{-a}$ are one on these
circles, so the errors are uniform in $j$ and $a$.
\end{proof}

\begin{proof}[Proof of \Tref{thm:rect}]
The coefficient of $z$ in $z^{\Omega(d)}$ detects rational primes.
At $z=0$ the only surviving term of the ideal series in
\eqref{eq:rectseries} is the unit ideal. Thus
$\mathcal H_{\rm av}(s,0)=\frac{4}{\pi}$ is constant in $s$.
Since $1/\Gamma(z-\nu)$ vanishes at zero for every $\nu\ge0$
and $1/\Gamma(z)=z+O(z^2)$, only $\nu=0$ contributes to the
linear coefficient in \eqref{eq:rectdensity}. It follows from
\eqref{eq:rectmarginal} that
\begin{equation}\label{eq:rectprime}
 \sup_{I\subset[N,2N]}
 \left|\sum_{m\le H}\pi_m(I)-
      \frac{4}{\pi}\int_0^H\!\int_I\frac{\dd x\dd y}{\log(x^2+y^2)}\right|
 \ll_{\eps,A}NH L^{-A}.
\end{equation}
For $z=-1$ and $u=1$ the two weights give $\lambda(d)$ and
$\mu(d)$, respectively. Since $1/\Gamma(-1-\nu)=0$ for
$\nu\ge0$, both densities vanish identically. Equation
\eqref{eq:rectweighted} therefore gives
\[
 \sup_{I\subset[N,2N]}\left|
   \sum_{m\le H}\sum_{n\in I\cap\Z} f(n^2+m^2)\right|
     \ll_{A,\eps} NH L^{-A}\qquad(f=\lambda,\mu).
\]
\end{proof}

\section{Ordinates in arithmetic progressions}\label{sec:arithmetic}

We finish by comparing the main term for a rectangle with the sum
of the expected main terms on its horizontal lines. Let
$\rho_m(p)$ and $h_p$ be as in \isec{sec:block}, and put
\[
 \Sf(m)=\prod_p\frac{1-\frac{\rho_m(p)}{p}}{1-\frac{1}{p}},
\]
where the primes are taken in increasing order. For $p\nmid m$
we have $\rho_m(p)=1+\chi_{-4}(p)$, whereas $\rho_m(p)=1$ for
$p\mid m$. The product therefore converges by the prime number
theorem in arithmetic progressions.

Fix $A,C,\eps>0$. Let $q\le L^C$ and $a\bmod q$ be a residue
class. For intervals $I\subset[N,2N]$ and $J\subset[0,H]$ put
\[
 \mathcal L_m(I)=\Sf(m)\int_I\frac{\dd x}{\log(x^2+m^2)},\qquad
 \mathcal T_{I,J}=\int_J\int_I\frac{\dd x\dd y}{\log(x^2+y^2)}.
\]
As before, we sum only over positive integers $m$.

\begin{cor}\label{cor:lowAP}
Uniformly for
$N^{\frac{7}{27}+\eps}\le H\le N$ and $a,q,I,J$ as above,
we have
\begin{align}
 \sum_{\substack{m\in J\\m\equiv a\bmod q}}\pi_m(I)
 &=\frac{4}{\pi q}\prod_{p\mid q}
   \frac{1-\rho_a(p)/p}{h_p}\,\mathcal T_{I,J}
   +O_{A,C,\eps}(NH L^{-A}),\label{eq:APrect}\\
 \sum_{\substack{m\in J\\m\equiv a\bmod q}}
       \big(\pi_m(I)-\mathcal L_m(I)\big)
 &\ll_{A,C,\eps} NH L^{-A}.\label{eq:APerrors}
\end{align}
The estimate \eqref{eq:APerrors} also holds with
$\pi_m(I)-\mathcal L_m(I)$ replaced by
$\sum_{n\in I\cap\Z}F(n^2+m^2)$ for $F=\lambda$ or $\mu$.
\end{cor}

\begin{proof}
We use a smooth approximation to $\1_{I\times J}$ as at the end of
\isec{sec:block}. Apply \Pref{prop:offrect} with
$F(\aaI)=z^{\Omega(\N\aaI)}$, $|z|=1$, and average over $h$
as in \eqref{eq:APzero}. Taking the coefficient of $z$ by Cauchy's
formula leaves only ideals of prime norm. These are coprime to $(q)$
since their norms are at least $X>q$. Thus the multiplier in the
zero frequency is the constant
\[
 \frac{1}{q}\prod_{p\mid q}\frac{1-\rho_a(p)/p}{h_p}.
\]
This constant is a proportion of residue classes and hence at most
one. The evaluation of \eqref{eq:rectzero} and the calculation of
the linear coefficient in \eqref{eq:rectprime} apply without change
with $[0,H]$ replaced by $J$. Removing the smoothing proves
\eqref{eq:APrect}.

To compare the main terms, we separate the local factors at primes
dividing $m$. This gives
\[
 \Sf(m)=\Sf(1)\sum_{d\mid m}f(d),\qquad
 f(d)=\mu^2(d)\1_{2\nmid d}\prod_{\substack{p\mid d\\p>2}}
       \frac{\chi_{-4}(p)}{p-1-\chi_{-4}(p)}.
\]
For $d\le H$ the number of multiples of $d$ in $J$ which are
congruent to $a\bmod q$ is
$\frac{|J|(d,q)}{dq}\1_{(d,q)\mid a}+O(1)$.
Since $|f(d)|\le\tau_2(d)/d$, the total rounding error and the
error in extending the main sum to $d>H$ are $O(L^2)$. Thus
\[
 \sum_{\substack{m\in J\\m\equiv a\bmod q}}\Sf(m)
 =\frac{|J|\Sf(1)}{q}\sum_{d\ge1}
     \frac{f(d)(d,q)}{d}\1_{(d,q)\mid a}+O(L^2).
\]
At an unrestricted prime the factor in this mean, including the
corresponding factor of $\Sf(1)$, is $1-\chi_{-4}(p)/p$.
At $p\mid q$ the local density is fixed by $a$. Using
$L(1,\chi_{-4})=\pi/4$, we obtain
\[
 \frac{\Sf(1)}{q}\sum_{d\ge1}
     \frac{f(d)(d,q)}{d}\1_{(d,q)\mid a}
 =\frac{4}{\pi q}\prod_{p\mid q}\frac{1-\rho_a(p)/p}{h_p}.
\]
Partial summation against $y\mapsto\int_I\frac{\dd x}{\log(x^2+y^2)}$
now gives the main term in \eqref{eq:APrect} with error $O(NL^2)$.
Subtracting proves \eqref{eq:APerrors}.

For the two sign sums we take $z=-1$ and $u=1$ in the two weights
of \isec{sec:rectexp}. To evaluate the corresponding zero frequency
we write $\aaI=\ddI\bbI$, with $\ddI$ supported over the primes
dividing $q$ and $(\bbI,(q))=1$. Then
$Z_{a;q}^{\rm AP}(\aaI)=Z_{a;q}^{\rm AP}(\ddI)$, so the Dirichlet
series of the modified weight equals
\[
 \zeta_K(s)^{-1}
 \prod_{p\nmid q}\big\{h_p(s)^{-1}D_{p,F}(s)\big\}
 \prod_{p\mid q}h_p(s)^{-1}
 \sum_{\ddI}\frac{F(\ddI)Z_{a;q}^{\rm AP}(\ddI)}{(\N\ddI)^s}.
\]
Here $K=\Q(\ii)$ and the sum is over the indicated $\ddI$.
In the strip $\sigma\ge1-c/\log T$, $T=L^B$, the last product
and sum together are bounded in absolute value by
\[
 \prod_{p\mid q}h_p(\sigma)^{-2}\ll_{B,C}L^{O(1)}.
\]
Indeed $p^{1-\sigma}\ll_{B,C}1$ for $p\mid q$. The product over
$p\nmid q$ converges absolutely and is uniformly bounded in this
strip for large $N$. We may thus shift the contour as in the proof
of \Pref{prop:rectangle}. The reciprocal zeta function vanishes
at $1$, so we cross no singularity. The new integral and the
truncation errors are $O_{A,C,\eps}(NH L^{-A})$. This proves
the remaining assertions.
\end{proof}

In particular, we may partition the ordinates into $L^{O(1)}$
intervals and subdivide each interval into residue classes modulo
an integer $q\le L^C$. Each resulting class may have its own
interval $I$. Applying \Corref{cor:lowAP} with a larger value of
$A$ gives the same logarithmic saving after taking absolute
values of the sums over the separate classes and adding them.

\label{last}
\end{document}